\documentclass[12pt]{article}
\usepackage{amsmath, amssymb, amsthm, mathrsfs, bm}
\usepackage{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{cleveref}
\allowdisplaybreaks
\hypersetup{
	colorlinks=true,
	linkcolor=blue,
	citecolor=blue,
	urlcolor=blue
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\SSp}{\mathcal{S}}
\newcommand{\RRW}{\mathcal{R}_W}
\newcommand{\QQ}{\mathcal{Q}}
\newcommand{\BT}{\mathcal{BT}}
\providecommand{\bm}[1]{\boldsymbol{#1}}

\title{The full Chebyshev atlas of surfaces with $K=-1$: exact fibers of the immersion map, the Amsler core as the topological center of the atlas, and the homotopy type of the $2\pi$-shift quotient of the sine--Gordon solution space}
\author{Anton Yu. Kalmykov \thanks{\small{Corresponding author e-mail: anton@kalmykov.net}}\\\small{Independent researcher, Moscow, Russia}\\[0.5ex]
	Alexander Timmermans\\\small{Independent researcher,  Utrecht, The Netherlands}
}
\date{}

\begin{document}
	\maketitle
	
	\begin{abstract}
		We show that the full atlas of normalized $K=-1$ Chebyshev reconstructions admits an explicit one-dimensional topological core: the classical Amsler family of pseudospherical surfaces. Let $W=[-L,L]^2$ and let $\mathcal S$ be the set of all $C^\infty$ solutions of the sine--Gordon equation $f_{xy}=\sin f$ on $W$; the normalized Chebyshev reconstruction $r(\omega)$, $\omega\in\mathcal S$, produces the reconstruction space $\mathcal R_W$ of the atlas, an immersion precisely on \(\{\sin\omega\ne0\}\). The full reconstruction space includes singular maps; its genuine local \(K=-1\) immersions are the restrictions to open subsets on which \(\sin\omega\ne0\). The fibers of $r$ are classified exactly: $r(\omega)=r(\omega')$ if and only if $\omega'-\omega$ is a constant multiple of $2\pi$, the competitor $\omega'=-\omega+2\pi k$ acting instead by the rotation of the patch about the $e_1$-axis. Consequently the quotient $\mathcal Q=\mathcal S/2\pi\mathbb Z$ is a $K(\mathbb Z,1)$-space and $\mathcal R_W\cong S^1\times\mathcal D_0$ with $\mathcal D_0=\{(\alpha,\beta):\alpha(0)=\beta(0)=0\}$; this product model identifies the core: $\mathcal R_W$ strongly deformation retracts onto the circle of constant-Goursat-data reconstructions, which is precisely the Amsler family $r(\Psi(c,c))$, $c\in\mathbb R/2\pi\mathbb Z$. The core is characterized within the normalized parametrized reconstruction, relative to its chosen characteristic axes: a reconstruction belongs to it if and only if both characteristic coordinate axes are straight. Its structure is described completely: the only everywhere rank-one members are the degenerate lines $r(0)$ and $r(\pi)$; the two origin-degeneracy walls are contractible and removing them leaves exactly two contractible components; every nonconstant Amsler-type member meets the degeneracy locus on every sufficiently large window. As corollaries, $\mathcal R_W$ is path-connected but not contractible, the genuine-immersion subspace splits into two clopen sign sectors, and the normalized Goursat data are recovered from $r(\omega)$ alone by a constructive signed ODE procedure with two-sided quantitative stability.
	\end{abstract}
	
	
	
	\tableofcontents
	\newpage
	
	\section*{Definitions and conventions}
	
	Let \(L>0\), \(W=[-L,L]^2\), and
	\[
	\SSp:=\{f\in C^\infty(W):\ f_{xy}=\sin f\ \text{in }W\}.
	\]
	Let
	\[
	\DD:=\{(\alpha,\beta)\in C^\infty([-L,L])^2:\ \alpha(0)=\beta(0)\},
	\]
	and let
	\[
	\Psi:\DD\to\SSp,\qquad \Psi(\alpha,\beta)=f,
	\]
	be the Goursat solution map: \(f\in\SSp\) is the unique solution of \(f_{xy}=\sin f\) with
	\[
	f(x,0)=\alpha(x),\qquad f(0,y)=\beta(y).
	\]
	For \(\omega\in\SSp\), let
	\[
	r(\omega)\in C^\infty(W,\RR^3)
	\]
	be the normalized Chebyshev map constructed in
	Section~\ref{sec:gw} (see also \cite{TK2026}, Sec.~4; the companion paper
	\cite{TK2026soft} describes an interactive, browser-based demonstration of the first and
	second B\"acklund iterations on the Amsler seed): first solve the
	Gauss--Weingarten system on the axis \(y=0\) with \(F(0,0)=I\), then in the columns, and
	set \(\bm r(0,0)=0\). By the identity \(r_x\times r_y=\sin\omega\,n\)
	(see Remark~\ref{rem:cuspidal}), \(r(\omega)\) is an immersion
	precisely on the open set \(\{\sin\omega\ne0\}\); the closed set
	\(\{\sin\omega=0\}\) is the degeneracy (singular) locus of the
	parametrization. Lemma~\ref{lem:darboux} supplies the local Chebyshev
	representation of such immersions, not the immersion criterion
	itself. Put
	\[
	\RRW:=\{r(\omega):\ \omega\in\SSp\}\subset C^\infty(W,\RR^3).
	\]
	All function spaces carry their Fr\'echet \(C^\infty\)-topologies.
	
	\paragraph*{Norms, imported results, and frame convention.}
	The following analytic inputs are imported from the mother document \cite{TK2026},
	version~1.9. Its Lemma~3 (``BT preserves $\mathcal S$'') gives existence,
	uniqueness, and preservation of the sine--Gordon solution class for one
	normalized B\"acklund step. Lemma~13 (``smooth dependence of the seed on the
	characteristic data'') gives the smooth Goursat solution map, and Lemma~20
	(``Lipschitz dependence of the seed on the data'') gives its quantitative
	continuity. Lemma~21 (``Lipschitz dependence of one B\"acklund step without
	derivative loss'') is the one-step estimate used below. Lemma~22 (``Lipschitz
	dependence of the immersion without derivative loss'') is the lossless
	reconstruction estimate invoked in Lemma~\ref{lem:imm}. The Darboux local
	representation is classical and is stated here in the form needed for this
	paper.
	
	For clarity, the two matrix conventions are related by an exact transpose.
	In the mother document the frame is the row matrix
	\[
	F_{\mathrm m}:=\begin{pmatrix}e_1^\top\\ e_2^\top\\ n^\top\end{pmatrix},
	\qquad (F_{\mathrm m})_x=P_{\mathrm m}F_{\mathrm m},\quad
	(F_{\mathrm m})_y=Q_{\mathrm m}F_{\mathrm m}.
	\]
	In this atlas the affine frame is
	\[
	F_{\mathrm a}:=\begin{pmatrix}E_{\mathrm a}&r\\0&1\end{pmatrix},
	\qquad E_{\mathrm a}:=(e_1,e_2,e_3),
	\qquad (F_{\mathrm a})_z=F_{\mathrm a}M_z(\omega),
	\quad z=x,y,
	\]
	where $e_3=n$ and $M_x,M_y$ are the $4\times4$ matrices in
	\eqref{eq:M}. Write $P_{\mathrm a}$ and $Q_{\mathrm a}$ for their leading
	$3\times3$ blocks, respectively. Then
	\[
	(E_{\mathrm a})_x=E_{\mathrm a}P_{\mathrm a},\qquad
	(E_{\mathrm a})_y=E_{\mathrm a}Q_{\mathrm a}.
	\]
	Consequently,
	\[
	E_{\mathrm a}=F_{\mathrm m}^{\top},\qquad
	P_{\mathrm a}=P_{\mathrm m}^{\top},\qquad
	Q_{\mathrm a}=Q_{\mathrm m}^{\top}.
	\]
	Thus the two frame systems are identical after transposition. They have the
	same initial frame $I_3$, the same initial position $r(0,0)=0$, and the same
	position equations
	\[
	r_x=e_1,\qquad r_y=\cos\omega\,e_1+\sin\omega\,e_2.
	\]
	In particular, the imported reconstruction and the atlas reconstruction
	use the same normalization; no additional rigid motion is present.
	
	The mother document writes $[u]_m$ for the maximum over all derivatives of
	order at most $m$ and, for vector- or matrix-valued functions, over all
	entries. The atlas also uses Euclidean norms on vectors and operator norms on
	matrices. These are equivalent in the fixed dimensions but are not
	numerically identical: for $v\in\mathbb R^3$,
	$|v|_2\le\sqrt3\,|v|_{\max}$, and for a $3\times3$ matrix $A$,
	$\|A\|_{\mathrm{op}}\le3\,|A|_{\max}$. The resulting dimension factors are
	included explicitly when needed or absorbed into constants depending on
	$k,L,R$.
	
	The periodicities used in the two papers have different meanings. The
	$2\pi\mathbb Z$-quotient here is the fibre symmetry of a single reconstruction,
	$r(\omega+2\pi k)=r(\omega)$. In the mother document, the final reconstructed
	map of a fixed chain is $4\pi$-periodic in each normalization constant
	$c_j$ separately, with the other data fixed; $2\pi$ need not be a period (the
	$4\pi$-periodicity lemma and its branch example). The simultaneous shift
	$g\mapsto g+2\pi$, $c\mapsto c+2\pi$ is instead a covariance of the
	B\"acklund system (Remark~11.9). These are separate mechanisms and are
	not the quotient relation used to define $\mathcal Q$.
	
	The frame equations and the local frame estimates used in this atlas are
	also written out and proved in its own Gauss--Weingarten section. Their
	agreement with the mother document's Section~4, Lemmas~4a--4c, is a convention
	and consistency check, not an additional imported dependency. Likewise,
	the sharpened frame estimate is proved here; its proof uses the imported
	immersion estimate through Lemma~\ref{lem:imm} for uniform frame bounds, while
	Corollary~\ref{cor:lossless} follows from the atlas's own frame estimate and
	Proposition~\ref{prop:stability}. It does not import the mother document's
	Theorem~23 as a separate premise. The mother paper's fixed-seed B\"acklund
	chains and reflection chambers are not identified with the atlas's full
	space $\mathcal R_W$, which ranges over all smooth seeds.
	
	\begin{lemma}[Goursat bijection and continuity]\label{lem:goursat}
		The map \(\Psi:\DD\to\SSp\) is a bijection. Moreover, for every \(k\ge0\), \(\Psi\) is
		continuous as a map from \(\DD\) with the \(C^k\)-norms into \(C^k(W)\): if
		\((\alpha_m,\beta_m)\to(\alpha,\beta)\) in \(C^k([-L,L])^2\), then
		\(\Psi(\alpha_m,\beta_m)\to\Psi(\alpha,\beta)\) in \(C^k(W)\). In particular,
		\(\Psi(0,0)=0\).
	\end{lemma}
	
	\begin{lemma}[BT preserves \(\SSp\)]\label{lem:bt}
		Let \(g\in\SSp\), \(a>0\), \(c\in\RR\). Then there exists a unique \(q\in\SSp\) satisfying
		\[
		(q+g)_x=-\frac{2}{a}\sin\frac{q-g}{2},\qquad
		(q-g)_y=-2a\sin\frac{q+g}{2},
		\]
		and \(q(0,0)=c\). We write \(q=\BT_a(g;c)\).
	\end{lemma}
	
	\begin{lemma}[continuity of the immersion]\label{lem:imm}
		The mother document \cite{TK2026} (Lemma "Lipschitz
		dependence of the immersion without derivative loss") proves the
		\emph{lossless} estimate: writing \([\cdot]_m\) for the maximum-entry $C^m$-norm convention of
		\cite{TK2026} (see Lemma~\ref{lem:bt-lip} below); for scalar-valued
		functions this is the usual maximum $C^m$ norm, while for vector- and
		matrix-valued functions the maximum is also taken over entries;
		for every \(k\ge0\) and every \(R>0\)
		there is a constant \(C(k,L,R)>0\), depending only on \(k,L,R\), such
		that for all \(\omega_1,\omega_2\in\SSp\) with
		\([\omega_1]_{k}\le R\) and \([\omega_2]_{k}\le R\),
		\[
		[F(\omega_1)-F(\omega_2)]_{k}
		+[r(\omega_1)-r(\omega_2)]_{k+1}
		\le C(k,L,R)\,\|\omega_1-\omega_2\|_{C^{k}(W)}.
		\]
		Since \(\|\eta\|_{C^{k}(W)}\le\|\eta\|_{C^{k+1}(W)}\) and, for the
		Euclidean vector-valued norm, \(\|\Delta r\|_{C^{k}(W,\RR^3)}
		\le\sqrt3\,[\Delta r]_{k+1}\), this lossless estimate implies the
		following weaker derivative-losing form, which is the form used
		throughout this paper: for all
		\(\omega_1,\omega_2\in\SSp\) with
		\(\|\omega_1\|_{C^{k+1}(W)}\le R\) and \(\|\omega_2\|_{C^{k+1}(W)}\le R\),
		\[
		\|r(\omega_1)-r(\omega_2)\|_{C^k(W,\RR^3)}
		\le \sqrt3\,C(k,L,R)\,\|\omega_1-\omega_2\|_{C^{k+1}(W)}.
		\]
		(Neither estimate asserts that dependence on \(R\)
		is necessary at every regularity level.)
		In particular, if \(t\mapsto\omega_t\) is a continuous curve in the
		\(C^{k+1}(W)\)-topology, then \(t\mapsto r(\omega_t)\) is continuous in
		\(C^k(W,\RR^3)\). Since \([0,1]\) is compact, the image of this curve
		is automatically bounded in \(C^{k+1}(W)\). As \(k\ge0\) is arbitrary,
		\(\omega\mapsto r(\omega)\) is continuous from \(\SSp\) into the
		Fr\'echet space \(C^\infty(W,\RR^3)\).
	\end{lemma}
	
	\begin{lemma}[the zero seed]\label{lem:zero}
		For \(\omega\equiv0\), a direct check from \(M_z(0)\) in \eqref{eq:M} gives
		\[
		r(0)(x,y)=(x+y,0,0)\qquad((x,y)\in W).
		\]
		Thus \(r(0)\) is a rank-one reconstruction onto a line; it is not the point
		\(0\in\RR^3\).
	\end{lemma}
	
	\begin{lemma}[norms]\label{lem:4a}
		Writing the Gauss--Weingarten system \eqref{eq:gw} as \(F_z=F\,M_z(\omega)\), let
		\[
		P(p):=
		\begin{pmatrix}0&p&0\\ -p&0&-1\\ 0&1&0\end{pmatrix}
		\qquad\text{and}\qquad
		Q(\omega):=
		\begin{pmatrix}0&0&-\sin\omega\\ 0&0&\cos\omega\\ \sin\omega&-\cos\omega&0\end{pmatrix}
		\]
		denote the \(3\times3\) leading blocks of \(M_x(\omega)\) (with \(p:=\omega_x\))
		and \(M_y(\omega)\) respectively. (a) \(P(\cdot)\) and \(Q(\cdot)\) are
		skew-symmetric, and the \(Q\)-block of \eqref{eq:gw} reads \(Q_z=Q\,S_z\)
		with \(S_x=P(\omega_x)\), \(S_y=Q(\omega)\). Therefore
		\[
		(QQ^\top)_z=Q(S_z+S_z^\top)Q^\top=0
		\]
		for \(z=x,y\), so \(QQ^\top=I\) from \(Q(0,0)=I\); hence \(Q\) is
		orthogonal and \(\det Q=+1\) by continuity. The frame
		\((\bm e_1,\bm e_2,\bm e_3)\) is orthonormal at every point.
		Note that the full \(4\times4\) matrix \(F\) is
		\(\bigl(\begin{smallmatrix}Q&\bm r\\ 0&1\end{smallmatrix}\bigr)\) and is
		\emph{not} orthogonal; only its \(Q\)-block is. (b) The operator norm of a
		skew-symmetric \(3\times3\) matrix equals the Euclidean length of its axis
		vector. Hence
		\[
		\|P(p)\|=\sqrt{1+p^2},\qquad
		\|Q(\omega)\|=1,
		\]
		\[
		\|P(p)-P(p')\|=|p-p'|,\qquad
		\|Q(\omega)-Q(\omega')\|
		=|e^{i\omega}-e^{i\omega'}|
		\le d(\omega-\omega')
		\]
		by 
		\begin{equation*}\label{eq:E3}\tag*{E3}
			|e^{i\alpha}-e^{i\beta}|\le d(\alpha-\beta).
		\end{equation*}
		where \(d(s):=\min_{k\in\mathbb Z}|s-2\pi k|\) is the geodesic distance on
		\(\mathbb R/2\pi\mathbb Z\).
	\end{lemma}
	
	\begin{lemma}[Darboux local representation]\label{lem:darboux}
		Let \(X:U\to\RR^3\) be a \(C^\infty\) immersion with constant curvature \(K=-1\). Then, after
		restricting to a sufficiently small open set and applying a rigid motion of
		\(\RR^3\), \(X\) coincides with \(r(\omega)\) for some \(\omega\in\SSp\), where
		the domain is identified with a sub-square of \(W\); the existence of the
		Chebyshev coordinates is the classical Darboux theorem \cite{Darboux1896,Eisenhart1909}: one first
		reparametrizes \(X\) into asymptotic coordinates and then rescales them into
		Chebyshev coordinates with \(E=G=1\), \(F=\cos\omega\) (the classical
		construction of Chebyshev nets \cite{Chebyshev1878,Eisenhart1909}); and the identification
		with the normalized immersion \(r(\omega)\) uses the Gauss--Weingarten system
		of Section~\ref{sec:gw}. The rigid motion may be
		chosen orientation-preserving: with the Chebyshev normalization
		\(\bm X_u=\bm e_1\), \(\bm X_v=\cos\omega\,\bm e_1+\sin\omega\,\bm e_2\),
		on the open set \(\{\sin\omega\ne0\}\) the vector
		\(\bm e_2=(\bm X_v-\cos\omega\,\bm e_1)/\sin\omega\) is a unit vector orthogonal
		to \(\bm e_1\), so \((\bm e_1,\bm e_2,\bm e_3)\) with \(\bm e_3=\bm e_1\times\bm e_2\)
		is a positively oriented orthonormal frame, and the rigid motion carrying this
		frame and the base point to \((0,I)\) has rotation part in \(SO(3)\).
		Conversely, every \(r(\omega)\) with
		\(\omega\in\SSp\) satisfies the Gauss--Weingarten system of a Chebyshev net with \(K=-1\)
		on the open set \(\{\sin\omega\ne0\}\). On that set, \(r(\omega)\) is an immersion and is
		locally isometric to the hyperbolic plane \(H^2\).
	\end{lemma}
	
	\begin{remark}[geometric meaning of the zero set \(\{\sin\omega=0\}\)]\label{rem:cuspidal}
		Since \(r_x\times r_y=\sin\omega\,n\), the smooth map \(r(\omega)\) fails to
		be an immersion precisely on \(\Sigma(r):=\{\sin\omega=0\}\), the
		\emph{singular (degeneracy) locus} of the parametrization. On each connected
		component of \(\{\sin\omega\ne0\}\), the image of \(r(\omega)\)
		is a piece of a pseudospherical surface with \(K=-1\). A point of
		\(\Sigma(r)\) is not automatically a cuspidal edge of a front: the signed
		area density is, up to orientation, \(\lambda=\det(\bm r_x,\bm r_y,n)=\sin\omega\),
		and at a point with \(\omega\in\pi\mathbb Z\) one has \(d\lambda=\pm d\omega\), so
		\(d\omega\ne0\) is a necessary nondegeneracy condition for a
		cuspidal-edge-type singularity; when it fails, the zero is degenerate (for
		\(\omega\equiv0\) the locus \(\Sigma(r)=W\) is two-dimensional and
		\(r(0)\) has rank one everywhere). We therefore say ``degeneracy locus''
		unconditionally and reserve ``cuspidal edge'' for cases where a
		nondegeneracy criterion has been checked. For the one-soliton solution
		\(q_a=4\arctan\bigl(e^{-x/a-ay}\bigr)\), the set \(\Sigma(r)=\{y=-x/a^2\}\) is a
		line on which \(dq_a\ne0\) (indeed \(dq_a=2\operatorname{sech}(u)\,du\) for
		\(u=-x/a-ay\)), so the zeros are nondegenerate, in direct analogy with the
		classical pseudosphere, whose cuspidal edge is of exactly this kind; the
		local front-singularity type is not verified here. For the zero solution
		\(\omega\equiv0\), one has \(\Sigma(r)=W\), and \(r(0)\) is the degenerate
		line \((x+y,0,0)\).
	\end{remark}
	
	\begin{lemma}[Lipschitz dependence of one B\"acklund step]\label{lem:bt-lip}
		B\"acklund transformation:
		\begingroup
		\renewcommand{\theHequation}{BT}
		\begin{equation}\label{eq:BT}\tag{BT}
			(q+g)_x=-\frac2a\sin\frac{q-g}{2},\qquad
			(q-g)_y=-2a\sin\frac{q+g}{2}.
		\end{equation}
		\endgroup
		
		Let $g_1,g_2\in\mathcal S$, $a_i\in[R^{-1},R]$, $|c_i|\le R$, $[g_i]_{k}\le R$, and let
		$q_i$ be the solution of \eqref{eq:BT} with seed $g_i$, parameter $a_i$,
		$q_i(0,0)=c_i$. Here $[f]_m:=\max_{i+j\le m}\|\partial_x^i\partial_y^jf\|_{C^0(W)}$ denotes the standard $C^m$-norm convention of \cite{TK2026} (so that $[f]_{m+1}=\max\bigl([f]_0,[f_x]_m,[f_y]_m\bigr)$). Then $[q_i]_k\le C$ and
		\[
		[q_1-q_2]_k\le 	C\bigl(|a_1-a_2|+|c_1-c_2|+[g_1-g_2]_{k}\bigr),\qquad C=C(k,L,R).
		\]
		This is Lemma "Lipschitz dependence of one B\"acklund step without derivative loss" of \cite{TK2026}; the proof, based on the
		axis--column ODE formulation of \eqref{eq:BT} and a
		Gronwall induction over the $C^m$-norms (together with the
		Banach-algebra estimates of \cite{TK2026}), is given there and is not
		repeated. The weaker derivative-losing form
		$[q_1-q_2]_k\le C\bigl(|a_1-a_2|+|c_1-c_2|+[g_1-g_2]_{k+1}\bigr)$, quoted
		in earlier versions of this paper, follows a fortiori; in the body of
		this paper only the resulting continuity statements are used.
	\end{lemma}
	% ============================================================
	\section{The Gauss--Weingarten system in matrix form}\label{sec:gw}
	
	Let \(F=(\bm e_1,\bm e_2,\bm e_3,\bm r)\) be the frame-and-position matrix; in
	block form
	\[
	F=\begin{pmatrix}Q&\bm r\\ 0&1\end{pmatrix},
	\]
	and \(\eqref{eq:gw}\) preserves the bottom row \((0,0,0,1)\) and the condition
	\(Q^tQ=I\) (with \(\det Q=+1\) by continuity from \(Q(0,0)=I\)). The system
	\eqref{eq:gw}, i.e.
	\begin{equation}\label{eq:gw}
		\begin{aligned}
			&\bm r_x=\bm e_1, &&\bm r_y=\cos\omega\,\bm e_1+\sin\omega\,\bm e_2,\\
			&\bm e_{1x}=-\omega_x\bm e_2, &&\bm e_{1y}=\sin\omega\,\bm e_3,\\
			&\bm e_{2x}=\omega_x\bm e_1+\bm e_3, &&\bm e_{2y}=-\cos\omega\,\bm e_3,\\
			&\bm e_{3x}=-\bm e_2, &&\bm e_{3y}=-\sin\omega\,\bm e_1+\cos\omega\,\bm e_2,
		\end{aligned}
	\end{equation}
	is linear and first-order: \(F_z=F\,M_z(\omega)\), \(z=x,y\), with
	\begin{equation}\label{eq:M}
		M_x(\omega)=
		\begin{pmatrix}
			0&\omega_x&0&1\\
			-\omega_x&0&-1&0\\
			0&1&0&0\\
			0&0&0&0
		\end{pmatrix},
		\qquad
		M_y(\omega)=
		\begin{pmatrix}
			0&0&-\sin\omega&\cos\omega\\
			0&0&\cos\omega&\sin\omega\\
			\sin\omega&-\cos\omega&0&0\\
			0&0&0&0
		\end{pmatrix}.
	\end{equation}
	With \(F(0,0)=I\) the solution is unique, and \(r(\omega)\) (the fourth column of \(F\))
	is well defined; this is exactly the normalization used in
	Proposition~\ref{prop:kernel} and Theorem~\ref{thm:main}. The system \eqref{eq:gw}
	is compatible precisely when \(\omega_{xy}=\sin\omega\) (so, in particular, for every
	\(\omega\in\SSp\)): the integrability condition \(F_{xy}=F_{yx}\) for \(F_z=F\,M_z(\omega)\)
	reads
	\[
	M_xM_y-M_yM_x=(M_x)_y-(M_y)_x,
	\]
	and the entrywise computation of this matrix identity reduces to the single
	Gauss--Codazzi equation \(\omega_{xy}=\sin\omega\), the remaining entries being
	identities in \(\omega_x,\omega_y,\sin\omega,\cos\omega\). Note that the only entries of
	\(M_x\) and \(M_y\) that depend on \(\omega\) are the \(\omega_x\)-entries and the
	\((\sin\omega,\cos\omega)\)-entries; the structural blocks
	\(\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)\) in the
	\((\bm e_2,\bm e_3)\)-corner and the unit in \(\bm r_x=\bm e_1\) are \(\omega\)-independent.
	This rigidity is what drives Proposition~\ref{prop:kernel}.
	
	% ============================================================
	\section{Injectivity of \texorpdfstring{\(r\)}{r}}\label{sec:kernel}
	
	\begin{proposition}[kernel of \(r\): exact classification]\label{prop:kernel}
		Let \(\omega,\omega'\in\SSp\). Then
		\[
		r(\omega)=r(\omega')\ \text{in } C^\infty(W,\RR^3)
		\quad\Longleftrightarrow\quad
		\omega'-\omega\equiv 2\pi k
		\]
		for some constant \(k\in\mathbb Z\). In particular
		\[
		r(\omega)=r(\omega+2\pi k)\qquad(k\in\mathbb Z\ \text{constant}).
		\]
	\end{proposition}
	
	\begin{proof}
		\emph{(\(\Leftarrow\))} \(M_z(\omega+2\pi k)=M_z(\omega)\) for \(z=x,y\) by
		\(\eqref{eq:M}\); the propagator, hence \(F\), hence \(\bm r\), coincide.
		
		\emph{(\(\Rightarrow\))} Assume \(\bm r(\omega)=\bm r(\omega')=:\bm r\). Then
		\(\bm r_x=\bm e_1=(\bm e_1)'\) pointwise on \(W\). Define
		\[
		C:=F^{-1}F'\in C^\infty\bigl(W,GL(4)\bigr),
		\qquad C(0,0)=I .
		\]
		Because both \(F,F'\) have the block form
		\(\bigl(\begin{smallmatrix}Q&\bm r\\0&1\end{smallmatrix}\bigr)\) and the fourth columns
		coincide (\(\bm r'=\bm r\)), we get
		\[
		C=\begin{pmatrix}R&0\\ 0&1\end{pmatrix},
		\qquad R=Q^tQ'\in SO(3),\qquad R\bm e_1=\bm e_1,
		\]
		the last relation from \(\bm e_1'=\bm e_1\). An orthogonal \(3\times3\) matrix with first
		column \(\bm e_1\) is a rotation about the \(\bm e_1\)-axis (its first \emph{row} is
		\(\bm e_1^t\) as well, the rows being orthonormal and orthogonal to \(\bm e_1\)). Hence
		for some \(\theta\in C^\infty(W,\RR)\),
		\[
		C=
		\begin{pmatrix}
			1&0&0&0\\
			0&p&-\sigma&0\\
			0&\sigma&p&0\\
			0&0&0&1
		\end{pmatrix},
		\qquad p=\cos\theta,\ \ \sigma=\sin\theta,
		\qquad \theta(0,0)=0 .
		\]
		
		\emph{Step 1: the matching identity.} Differentiating \(F'=FC\) and using
		\(F_z=F\,M_z(\omega)\), \(F'_z=F'\,M_z(\omega')\):
		\begin{equation}\label{eq:match}
			C_z=C\,M_z(\omega')-M_z(\omega)\,C,\qquad z=x,y .
		\end{equation}
		Recall that
		\(\partial C/\partial\theta=\bigl(\begin{smallmatrix}0&0&0&0\\
			0&-\sigma&-p&0\\ 0&p&-\sigma&0\\ 0&0&0&0\end{smallmatrix}\bigr)\): the only
		\(\theta\)-sensitive entries of \(C_z\) are \((2,2),(2,3),(3,2),(3,3)\), with values
		\(-\sigma\,\theta_z,\ -p\,\theta_z,\ p\,\theta_z,\ -\sigma\,\theta_z\) respectively.
		
		\emph{Step 2: \(\theta_x=0\).} Write \(w=\omega_x\), \(w'=\omega_x'\). We use two
		entries of \(\eqref{eq:match}\) for \(z=x\). Since
		\(\mathrm{col}_2(M_x(\omega'))=(w',0,1,0)^t\),
		\(\mathrm{row}_2(M_x(\omega))=(-w,0,-1,0)\), \(\mathrm{row}_3(M_x(\omega))=(0,1,0,0)\),
		\(\mathrm{col}_2(C)=(0,p,\sigma,0)^t\) and \(\mathrm{col}_3(C)=(0,-\sigma,p,0)^t\), the
		entries \((2,2)\) and \((3,2)\) of \(\eqref{eq:match}\) read
		\begin{align*}
			(2,2):\qquad
			\underbrace{-\sigma\,\theta_x}_{(C_x)_{22}}
			&=\underbrace{-\sigma}_{(CM_x(\omega'))_{22}=(0,p,-\sigma,0)\cdot(w',0,1,0)^t}
			-\underbrace{(-\sigma)}_{(M_x(\omega)C)_{22}=(-w,0,-1,0)\cdot(0,p,\sigma,0)^t}
			=0,\\[1mm]
			(3,2):\qquad
			\underbrace{p\,\theta_x}_{(C_x)_{32}}
			&=\underbrace{p}_{(CM_x(\omega'))_{32}=(0,\sigma,p,0)\cdot(w',0,1,0)^t}
			-\underbrace{p}_{(M_x(\omega)C)_{32}=(0,1,0,0)\cdot(0,p,\sigma,0)^t}
			=0 .
		\end{align*}
		Since \(\sigma^2+p^2=1\), the two equations force \(\theta_x=0\) on \(W\).
		
		\emph{Step 3: \(\theta_y=0\).} For \(z=y\), abbreviate \(s=\sin\omega\),
		\(c=\cos\omega\), \(s'=\sin\omega'\), \(c'=\cos\omega'\); recall
		\(\mathrm{col}_4(M_y(\omega'))=(c',s',0,0)^t\), \(\mathrm{col}_1=(0,0,s',0)^t\),
		\(\mathrm{col}_2=(0,0,-c',0)^t\), \(\mathrm{row}_1(M_y(\omega))=(0,0,-s,c)\),
		\(\mathrm{row}_2=(0,0,c,s)\), \(\mathrm{row}_3=(s,-c,0,0)\), \(\mathrm{col}_4(C)=e_4\),
		\(\mathrm{col}_1(C)=e_1\), \(\mathrm{col}_2(C)=(0,p,\sigma,0)^t\), and that the fourth
		\emph{row} of \(C\) is \((0,0,0,1)\). Also \((C_y)_{14}=(C_y)_{24}=0\), for a
		simple reason: the fourth \emph{column} of \(C\) is identically \(e_4\) (block
		form), hence its \(y\)-derivative vanishes entrywise, in particular in rows
		\(1\) and \(2\). Then the entries \((1,4)\),
		\((2,4)\), \((3,2)\), \((2,2)\) of \(\eqref{eq:match}\) read
		\begin{align*}
			(1,4):\qquad \underbrace{0}_{(C_y)_{14}} &= c'-c,\\
			(2,4):\qquad \underbrace{0}_{(C_y)_{24}} &= p\,s'-s,\\
			(3,2):\qquad \underbrace{p\,\theta_y}_{(C_y)_{32}}
			&=\underbrace{-p\,c'}_{(CM_y(\omega'))_{32}=(0,\sigma,p,0)\cdot(0,0,-c',0)^t}
			-\underbrace{(-c\,p)}_{(M_y(\omega)C)_{32}=(s,-c,0,0)\cdot(0,p,\sigma,0)^t}
			=0\quad\text{by }(1,4),\\
			(2,2):\qquad \underbrace{-\sigma\,\theta_y}_{(C_y)_{22}}
			&=\underbrace{\sigma c'}_{(CM_y(\omega'))_{22}=(0,p,-\sigma,0)\cdot(0,0,-c',0)^t}
			-\underbrace{c\,\sigma}_{(M_y(\omega)C)_{22}=(0,0,c,s)\cdot(0,p,\sigma,0)^t}
			=0\quad\text{by }(1,4).
		\end{align*}
		The entries \((C_y)_{32}\) and \((C_y)_{22}\) carry
		\(p\,\theta_y\) and \(-\sigma\,\theta_y\) respectively; since \(\sigma^2+p^2=1\), we get
		\(\theta_y=0\) on \(W\).
		
		\emph{Step 4: conclusion.} \(\theta\equiv0\) on the connected square \(W\) (with
		\(\theta(0,0)=0\)); hence \(C\equiv I\), \(F'=F\), and then \(\eqref{eq:match}\) gives
		\(M_z(\omega')=M_z(\omega)\) for \(z=x,y\). From \(\eqref{eq:M}\):
		\(\sin\omega'=\sin\omega\), \(\cos\omega'=\cos\omega\), and \(\omega'_x=\omega_x\).
		Therefore \(h:=\omega'-\omega\) is a \(C^\infty\) map \(W\to 2\pi\mathbb Z\); \(W\) is
		connected, so \(h\equiv 2\pi k\) with a constant \(k\in\mathbb Z\).
	\end{proof}
	
	\begin{remark}[mirror candidate]\label{rem:mirror}
		The near-fiber \(\omega'=-\omega+2\pi k\), \(k\in\mathbb Z\) (the restriction
		\(k\in\mathbb Z\) is essential: \((-\omega+2\pi c)_{xy}=-\sin\omega\), while
		\(\sin(-\omega+2\pi c)=-\sin\omega\) needs \(c\in\mathbb Z\); hence, for nonconstant \(\omega\) the
		admissible shifts are the integer ones, \(c\in\mathbb Z\); for a constant
		solution \(\omega\equiv m\pi\), \(m\in\mathbb Z\), every constant candidate
		\(\omega'\equiv2\pi c\) with \(c\in\frac12\mathbb Z\) also lies in \(\SSp\),
		but then both \(\omega\) and \(\omega'\) are constant solutions and
		Proposition~\ref{prop:kernel} applies unchanged), satisfies
		\(\sin\omega'=\sin(-\omega)=-\sin\omega\) and \(\cos\omega'=\cos\omega\), i.e.\
		it shares with \(\omega\) the value of \(\cos\omega\), not of \(\sin\omega\), the
		latter changing sign; one checks \(C\,M_z(\omega)=(M_z(\omega')\,C)\) for
		\[
		C=\operatorname{diag}(1,-1,-1,1)=\begin{pmatrix}R_1&0\\0&1\end{pmatrix},\qquad
		R_1:=\begin{pmatrix}1&0&0\\ 0&-1&0\\ 0&0&-1\end{pmatrix},
		\text{i.e.}\quad \bm r(\omega')=R_1\,\bm r(\omega),
		\]
		the rotation by \(\pi\) about the \(\bm e_1\)-axis (equivalently, the map sending
		\((\bm e_1,\bm e_2,\bm e_3)\) to \((\bm e_1,-\bm e_2,-\bm e_3)\)). Thus
		\(r(-\omega+2\pi k)=R_1^{-1}r(\omega)\ne r(\omega)\)
		unless \(r(\omega)\) is itself invariant under this half-turn. In that exceptional
		case the candidate already belongs to the constant-shift orbit of \(\omega\)
		(e.g.\ for \(\omega\equiv0\), the candidate \(-\omega+2\pi k\equiv2\pi k\) lies on
		the same constant-shift orbit as \(\omega\equiv0\), and
		\(R_1^{-1}r(0)=r(0)\), since \(r(0)(x,y)=(x+y,0,0)\) lies on the \(e_1\)-axis;
		in fact, from \(r_2=r_3=0\) it follows that \(\sin\omega=0\), so the exceptional
		case is exactly \(\omega\) constant equal to an integer multiple of \(\pi\));
		otherwise the mirror candidate is a
		different element of
		\(\RRW\), a point of a different fiber. This is consistent with
		Proposition~\ref{prop:kernel}: the fibers are exactly the constant \(2\pi\)-shifts.
	\end{remark}
	
	\begin{corollary}[fundamental slice]\label{cor:slice}
		Let \(\SSp_0:=\{\omega\in\SSp:\ \omega(0,0)\in(-\pi,\pi]\}\). Then
		\[
		r\big|_{\SSp_0}:\ \SSp_0\longrightarrow\RRW
		\]
		is a bijection. The fibers of \(r:\SSp\to\RRW\) are exactly the orbits of the free
		action of the constant shifts \(2\pi\mathbb Z\); the action is properly
		discontinuous in the Fr\'echet topology, since the \(C^0\)-distance between
		\(\omega\) and \(\omega+2\pi k\) is \(2\pi|k|\).
	\end{corollary}
	
	\begin{proof}
		Surjectivity: given \(\omega\in\SSp\), choose the unique \(k\in\mathbb Z\) such that
		\(\omega(0,0)+2\pi k\in(-\pi,\pi]\) (it exists and is unique because the interval has
		length \(2\pi\)) and put \(\omega':=\omega+2\pi k\in\SSp_0\); then
		\(r(\omega')=r(\omega)\) by Proposition~\ref{prop:kernel}. Hence
		\(r\big|_{\SSp_0}\) is a surjection onto \(\RRW\). Injectivity is
		Proposition~\ref{prop:kernel}: if
		\(\omega,\omega'\in\SSp_0\) and \(r(\omega)=r(\omega')\), then
		\(\omega'-\omega\equiv 2\pi k\); evaluating at \((0,0)\), both values lie in
		\((-\pi,\pi]\), so \(k=0\). Finally, the fibers are the orbits of the constant-shift
		action: by Proposition~\ref{prop:kernel}, \(r(\omega)=r(\omega+2\pi k)\) for constant
		\(k\), and no other coincidences occur. The action is free (a shift with
		\(\omega+2\pi k=\omega\) forces \(k=0\)) and properly discontinuous in the Fr\'echet
		topology: for \(\omega\in\SSp\) the \(C^0\)-ball \(U:=\{g:\ \|g-\omega\|_{C^0}<\pi\}\)
		satisfies \(\,\|(\omega+2\pi k)-\omega\|_{C^0}=2\pi|k|\), so
		\((U+2\pi k)\cap U=\varnothing\) for every \(k\ne0\) (the two open \(C^0\)-balls
		of radius \(\pi\) are at distance \(2\pi|k|\ge2\pi\), so even for \(|k|=1\) they
		touch at most along their boundaries but do not intersect), the translated
		neighborhoods being pairwise disjoint.
	\end{proof}
	
	% ============================================================
	\section{Path-connectedness}\label{sec:paths}
	
	\begin{theorem}[connected full Chebyshev atlas]\label{thm:main}
		The set \(\RRW\) is path-connected in \(C^\infty(W,\RR^3)\). More precisely, for every
		\(\omega\in\SSp\) there is a continuous path
		\[
		\gamma_\omega:[0,1]\to\RRW
		\]
		such that
		\[
		\gamma_\omega(0)=r(\omega),\qquad \gamma_\omega(1)=r(0).
		\]
		Consequently, for any \(\omega_1,\omega_2\in\SSp\) there is a continuous path in
		\(\RRW\) joining \(r(\omega_1)\) to \(r(\omega_2)\).
		
		Moreover, every finite B\"acklund chain of every seed lies in \(\RRW\): if \(n\ge0\),
		\(a_j>0\), \(c_j\in\RR\), \(\omega_0\in\SSp\), and
		\[
		\omega_j=\BT_{a_j}(\omega_{j-1};c_j),
		\]
		then \(r(\omega_n)\in\RRW\). Conversely, every element of \(\RRW\) is the trivial chain
		of its own seed. Hence the union of all BT-generated immersions is exactly \(\RRW\);
		this union statement is definitional (arbitrary seeds and zero-length chains are
		allowed) and is not a classification of B\"acklund reachability; see
		Remark~\ref{rem:not-orbits}.
		
		Finally, modulo orientation-preserving rigid motions and restriction to open subsets of
		the regular locus \(\{\sin\omega\ne0\}\), the regular pieces of elements of
		\(\RRW\) are exactly all Chebyshev local patches of \(C^\infty\) surfaces in
		\(\RR^3\) with \(K=-1\). Thus \(\RRW\) is a connected full atlas of all local
		\(H^2\)-regions in \(\RR^3\), with possible degeneracy loci \(\{\sin\omega=0\}\);
		the full space also contains singular reconstructions and is not restricted to
		everywhere-immersed maps. It is not a single smooth complete \(C^2\)-surface
		\(H^2\to\RR^3\).
	\end{theorem}
	
	\begin{proof}
		\emph{Step 1: Goursat data and the zero seed.}
		By Lemma~\ref{lem:goursat}, \(\Psi:\DD\to\SSp\) is a bijection and \(\Psi(0,0)=0\). For
		\(\omega\in\SSp\), put \(\alpha_\omega(x):=\omega(x,0)\),
		\(\beta_\omega(y):=\omega(0,y)\); then \((\alpha_\omega,\beta_\omega)\in\DD\) and
		\(\Psi(\alpha_\omega,\beta_\omega)=\omega\).
		By Lemma~\ref{lem:zero}, \(r(0)(x,y)=(x+y,0,0)\).
		
		\emph{Step 2: construction of the contraction path.}
		Fix \(\omega\in\SSp\). For \(t\in[0,1]\) define
		\[
		(\alpha_t,\beta_t):=(1-t)(\alpha_\omega,\beta_\omega)\in\DD,
		\qquad \omega_t:=\Psi(\alpha_t,\beta_t)\in\SSp,
		\]
		so that \(\omega_0=\omega\) and \(\omega_1=\Psi(0,0)=0\), and set
		\(\gamma_\omega(t):=r(\omega_t)\in\RRW\).
		
		We claim that \(\gamma_\omega\) is continuous from \([0,1]\) into
		\(C^\infty(W,\RR^3)\). Indeed, fix \(k\ge0\). The map \(t\mapsto(\alpha_t,\beta_t)\)
		is continuous from \([0,1]\) into \(C^{k+1}([-L,L])^2\); hence, by
		Lemma~\ref{lem:goursat} applied at level \(k+1\),
		\(t\mapsto\omega_t=\Psi(\alpha_t,\beta_t)\) is continuous from \([0,1]\) into
		\(C^{k+1}(W)\), and, since \([0,1]\) is compact, there is
		\(R=R(\omega,k+1)\) with
		\(\sup_{t\in[0,1]}\|\omega_t\|_{C^{k+1}(W)}\le R\). By Lemma~\ref{lem:imm}
		(applied with this \(R\)) and the continuity of \(t\mapsto\omega_t\) in
		\(C^{k+1}(W)\), the map \(t\mapsto r(\omega_t)\) is continuous
		from \([0,1]\) into \(C^k(W,\RR^3)\). Since \(k\ge0\) is arbitrary, \(\gamma_\omega\) is
		continuous into the Fr\'echet space \(C^\infty(W,\RR^3)\). Clearly
		\[
		\gamma_\omega(0)=r(\omega_0)=r(\omega),\qquad
		\gamma_\omega(1)=r(\omega_1)=r(0).
		\]
		Thus every \(r(\omega)\) is joined to \(r(0)\) by a continuous path in \(\RRW\).
		
		\emph{Step 3: path-connectedness.}
		Let \(\omega_1,\omega_2\in\SSp\). By Step 2 there are continuous paths
		\(\gamma_{\omega_1},\gamma_{\omega_2}:[0,1]\to\RRW\) with
		\(\gamma_{\omega_i}(0)=r(\omega_i)\), \(\gamma_{\omega_i}(1)=r(0)\), \(i=1,2\). Define
		the reversed path \(\widetilde\gamma_{\omega_2}(t):=\gamma_{\omega_2}(1-t)\) and
		concatenate:
		\[
		\Gamma(t):=
		\begin{cases}
			\gamma_{\omega_1}(2t),&0\le t\le\frac12,\\[2mm]
			\widetilde\gamma_{\omega_2}(2t-1),&\frac12\le t\le1 .
		\end{cases}
		\]
		Then \(\Gamma:[0,1]\to\RRW\) is continuous, \(\Gamma(0)=r(\omega_1)\), and
		\(\Gamma(1)=r(\omega_2)\). Hence \(\RRW\) is path-connected.
		
		\emph{Step 4: all BT chains lie in \(\RRW\) (definitional).}
		Let \(\omega_0\in\SSp\), \(a_j>0\), \(c_j\in\RR\), and
		\(\omega_j=\BT_{a_j}(\omega_{j-1};c_j)\). By Lemma~\ref{lem:bt}, \(\omega_j\in\SSp\) for
		every \(j\). Hence \(r(\omega_n)\in\RRW\) for every finite \(n\). Conversely, every
		element of \(\RRW\) is \(r(\omega)\) for some \(\omega\in\SSp\), which is the trivial
		chain of length \(0\) with seed \(\omega\). Therefore the union of all BT-generated
		immersions is exactly \(\RRW\). This step is \emph{definitional} rather than
		substantive: it rewrites the identity \(\RRW=r(\SSp)\) using
		Lemma~\ref{lem:bt} (\(\BT\) preserves \(\SSp\)) and the trivial-chain
		representation of each element. We record it because it identifies \(\RRW\) with
		the union of BT-generated families of \cite{TK2026}, not as an independent
		assertion; see Remarks~\ref{rem:substantive} and~\ref{rem:not-orbits}.
		
		\emph{Step 5: Darboux coverage.}
		Let \(X:U\to\RR^3\) be a \(C^\infty\) immersion with \(K=-1\). By the classical Darboux
		theorem \cite{Darboux1896,Eisenhart1909}, after restricting \(U\) and applying an orientation-preserving rigid motion, \(X\)
		admits asymptotic coordinates normalized to a Chebyshev net:
		\[
		\bm X_x=\bm e_1,\qquad \bm X_y=\cos\omega\,\bm e_1+\sin\omega\,\bm e_2,
		\]
		with \(E=G=1\), \(F=\cos\omega\). The Gauss--Codazzi equations for \(K=-1\) reduce to
		\(\omega_{xy}=\sin\omega\), and the Gauss--Weingarten reconstruction system is exactly
		\(\eqref{eq:gw}\), i.e.\ the system used to define \(F(\omega)\) and \(r(\omega)\) in
		Section~\ref{sec:gw}. By uniqueness of solutions of this compatible first-order system with the
		prescribed initial frame \(F(0,0)=I\), \(X\) coincides, after the rigid motion and
		restriction to a sufficiently small square \(W_0\subset W\), chosen with its
		corner at the origin of the coordinates, with \(r(\omega_0)\) for
		a solution \(\omega_0\) on \(W_0\). Such a restriction is determined by its axial
		data \(\alpha_0(x)=\omega_0(x,0)\), \(\beta_0(y)=\omega_0(0,y)\), defined on the
		axes of \(W_0\); these data satisfy \(\alpha_0(0)=\beta_0(0)\) and extend as
		\(C^\infty\)-functions to the full intervals \([-L,L]\) (standard extension of
		smooth functions from a subinterval), and the extensions can be chosen to coincide
		with \(\alpha_0,\beta_0\) on the axes of \(W_0\); solving the Goursat problem on all
		of \(W\) with the extended data
		(Lemma~\ref{lem:goursat}) therefore yields a global \(\omega\in\SSp\) whose
		restriction to \(W_0\) is \(\omega_0\). Thus \(X\) coincides with \(r(\omega)\) for an
		\(\omega\in\SSp\) defined on all of \(W\), on the sub-square \(W_0\).
		Conversely, Lemma~\ref{lem:darboux} shows that every \(r(\omega)\)
		with \(\omega\in\SSp\) satisfies the same Gauss--Weingarten system and is therefore a
		Chebyshev patch with \(K=-1\) on \(\{\sin\omega\ne0\}\). Since \(K=-1\) and the domain
		is locally simply connected, each nondegenerate patch is locally isometric to \(H^2\).
		Thus, modulo rigid motions and restrictions to open subsets of the regular
		locus \(\{\sin\omega\ne0\}\), the regular pieces of elements of
		\(\RRW\) cover exactly all local Chebyshev \(K=-1\) immersions in
		\(\RR^3\). The full space \(\RRW\) also contains singular
		reconstructions and is not restricted to everywhere-immersed maps. By
		Steps 2--4, \(\RRW\) is path-connected.
		We state the coverage for \(C^\infty\) immersions to keep the regularity
		classes matched with the definition of \(\SSp\): the Chebyshev angle of a
		merely \(C^2\) immersion need not be smooth, since a hyperbolic equation does
		not smooth its characteristic (axial) data, so a \(C^2\) version would
		require a separate low-regularity formulation, which we do not pursue here.
		
		\emph{Step 6: the Hilbert obstruction.}
		The family \(\RRW\) consists of local patches. Each patch is a genuine
		immersion on \(\{\sin\omega\ne0\}\); as a patch on the window \(W\), it
		terminates either at the boundary \(\partial W\) of the window or on the
		degeneracy loci \(\{\sin\omega=0\}\) (Remark~\ref{rem:cuspidal}), and a patch
		with \(\{\sin\omega=0\}\cap W=\varnothing\) is a genuine immersion on the whole
		of \(W\) (see Remark~\ref{rem:soliton}); none of them is a
		complete surface in the sense of Hilbert. Taken together, they do not
		produce a single smooth complete \(C^2\)-surface
		\(H^2\to\RR^3\). By Hilbert's theorem \cite{Hilbert1901}, no complete \(C^2\)-immersion of \(H^2\) into
		\(\RR^3\) with constant curvature \(K=-1\) exists.
		Hence ``full'' in the statement means
		``full atlas of local patches'', not ``one complete smooth surface''.
	\end{proof}
	
	\begin{proposition}[disconnection of the genuine-immersion locus]
		\label{prop:disconnected}
		The subset
		\[
		\RRW^{\mathrm{imm}}
		:=\bigl\{r(\omega)\in\RRW:\ \sin\omega\neq0\text{ on }W\bigr\}
		\]
		of reconstructions that are genuine immersions on the whole window \(W\)
		is disconnected. More precisely, it is the disjoint union
		\[
		\RRW^{\mathrm{imm}}=A_+\sqcup A_-,
		\qquad
		A_\pm:=\bigl\{r(\omega)\in\RRW^{\mathrm{imm}}:\ \pm\sin\omega>0\text{ on }W\bigr\},
		\]
		where both \(A_\pm\) are nonempty and open in the subspace topology of
		\(\RRW^{\mathrm{imm}}\). Consequently, no continuous path in
		\(\RRW^{\mathrm{imm}}\) joins a point of \(A_+\) to a point of \(A_-\),
		and the path-component count of \(\RRW^{\mathrm{imm}}\) is at least two.
		Here \(\pi_0\) denotes the set of path components: the clopen
		separation established below yields \emph{at least two connected
			components}, and since every path component is contained in a connected
		component, the number of path components is a fortiori at least two;
		this distinction matters because the equality \(\#\pi_0=2\) would require
		the individual \emph{path-connectedness} of the sectors (individual
		connectedness alone controls connected, not path-, components), which is
		not established.
		Equivalently, the disconnection established here is the inequality
		\(\#\pi_0(\RRW^{\mathrm{imm}})\ge2\); the equality \(\#\pi_0=2\) is
		contingent on the individual path-connectedness of \(A_+\) and \(A_-\), which is
		not proved in this paper (Remark~\ref{rem:sections-open}). Accordingly,
		\(A_+\) and \(A_-\) are called the two \emph{sign sectors} of
		\(\RRW^{\mathrm{imm}}\) throughout, not its connected components.
	\end{proposition}
	
	\begin{proof}
		\emph{Well-definedness and coverage.} Since \(W=[-L,L]^2\) is connected and
		\(\sin\omega\) is continuous, a solution with \(\sin\omega\neq0\) on \(W\)
		has \(\sin\omega\) of constant sign. So each element of
		\(\RRW^{\mathrm{imm}}\) lies in \(A_+\) or in \(A_-\), and
		\(A_+\cup A_-=\RRW^{\mathrm{imm}}\).
		
		\emph{Disjointness.} Suppose \(r(\omega)=r(\omega')\) with
		\(\sin\omega>0\) and \(\sin\omega'<0\) on \(W\). By
		Proposition~\ref{prop:kernel}, \(\omega'-\omega\equiv2\pi k\) for some
		\(k\in\mathbb Z\); hence \(\sin\omega'=\sin\omega>0\) on \(W\), a
		contradiction. So \(A_+\cap A_-=\varnothing\).
		
		\emph{Nonemptiness.} Let \(q(x,y):=4\arctan\bigl(e^{-x-y}\bigr)\), which is
		the one-soliton of Remark~\ref{rem:cuspidal} with parameter \(a=1\).
		Set \(q_+:=q(\cdot,\cdot+3L)\) and \(q_-:=q(\cdot,\cdot-3L)\). Since the
		sine--Gordon equation is invariant under translations in either variable,
		both \(q_+\) and \(q_-\) lie in \(\SSp\). For \((x,y)\in W=[-L,L]^2\) the
		quantity \(x+y\) ranges over \([-2L,2L]\), so
		\[
		-(x+y)-3L\in[-5L,-L]\subset(-\infty,0),
		\qquad
		-(x+y)+3L\in[L,5L]\subset(0,\infty).
		\]
		Hence \(e^{-(x+y)-3L}\in(0,1)\) and \(e^{-(x+y)+3L}\in(1,\infty)\) on \(W\).
		Because \(\arctan\) is strictly increasing with
		\(\arctan(1)=\pi/4\), this gives
		\(q_+\in(0,\pi)\) on \(W\) and \(q_-\in(\pi,2\pi)\) on \(W\). Thus
		\(\sin q_+>0\) and \(\sin q_-<0\) on \(W\), so
		\(r(q_+)\in A_+\) and \(r(q_-)\in A_-\). Both \(A_\pm\) are nonempty.
		
		\emph{Openness in \(\RRW^{\mathrm{imm}}\).} Let \(r(\omega_0)\in A_+\). Since
		\(W\) is compact and \(\sin\omega_0>0\) on \(W\), the quantity
		\(2\delta:=\min_W\sin\omega_0\) is strictly positive. The set
		\[
		U:=\{\omega\in\SSp:\ \sin\omega>\delta\text{ on }W\}
		\]
		is open in \(\SSp\), because the map \(\omega\mapsto\sin\omega\) from
		\(\SSp\) (with its Fr\'echet topology) to \(C^0(W)\) is continuous.
		By Theorem~\ref{thm:structure}(v), \(\tilde r:\QQ\to\RRW\) is a homeomorphism
		onto \(\RRW\). The set \(U\) is invariant under the constant \(2\pi\mathbb Z\)-shifts
		(\(\sin(\omega+2\pi k)=\sin\omega\)); hence, with \(q:\SSp\to\QQ\) the quotient map,
		\(q^{-1}(q(U))=U\), so \(q(U)\) is open in \(\QQ\). Therefore
		\(r(U)=\tilde r\,(q(U))\) is open in \(\RRW\) and contains
		\(r(\omega_0)\) (since \(\sin\omega_0\ge2\delta>\delta\) on \(W\)). Every
		element of \(r(U)\) has \(\sin>0\) on \(W\), so
		\(r(U)\cap\RRW^{\mathrm{imm}}\subset A_+\). Therefore \(r(\omega_0)\) is
		interior to \(A_+\) in \(\RRW^{\mathrm{imm}}\), and \(A_+\) is open in
		\(\RRW^{\mathrm{imm}}\). The same argument with \(\sin\omega_0<0\) shows
		\(A_-\) is open in \(\RRW^{\mathrm{imm}}\).
		
		\emph{Conclusion.} \(A_+\) and \(A_-\) are nonempty, disjoint, and open in
		\(\RRW^{\mathrm{imm}}\), and their union is \(\RRW^{\mathrm{imm}}\); thus
		\(\RRW^{\mathrm{imm}}\) is disconnected. The image of a connected set (in
		particular, of a continuous path) under a continuous map is connected, and
		a connected subset of the disjoint union \(A_+\sqcup A_-\) must lie
		entirely in one of the two pieces; hence no path in
		\(\RRW^{\mathrm{imm}}\) joins \(A_+\) to \(A_-\).
	\end{proof}	
	
	\begin{remark}[path-connectedness and the degeneracy locus]\label{rem:path-cuspidal}
		The path \(\gamma_\omega\) of Theorem~\ref{thm:main} is a path in
		\(C^\infty(W,\RR^3)\), not in the subset of genuine immersions. At each
		\(t\in[0,1]\) the map \(r(\omega_t)\) is smooth, and it is an immersion
		exactly on the open set \(\{\sin\omega_t\ne0\}\); on the complement
		\(\{\sin\omega_t=0\}\) (the degeneracy loci of the associated pseudospherical
		pieces, Remark~\ref{rem:cuspidal}) the parametrization degenerates. As
		\(t\to1\), the solution \(\omega_t=\Psi\bigl((1-t)\alpha_\omega,(1-t)\beta_\omega\bigr)\)
		tends to the zero solution \(\omega_1=0\); hence the terminal degeneracy
		locus \(\{\sin\omega_1=0\}\) is all of \(W\) (for \(t<1\) no uniform
		geometric statement about \(\{\sin\omega_t=0\}\) is made here; it can even be
		all of \(W\), namely for the zero seed). The terminal object \(r(0)\) is the
		degenerate line \((x+y,0,0)\).
		The subset of genuine immersions, i.e.\
		\(\{r(\omega):\ \sin\omega\ne0\text{ on }W\}\), is in fact
		\emph{disconnected}: by Proposition~\ref{prop:disconnected} it is the
		disjoint union of the two nonempty clopen sign sectors
		\(A_\pm=\{r(\omega):\ \pm\sin\omega>0\text{ on }W\}\), and no continuous
		path in this subspace joins \(A_+\) to \(A_-\). This is compatible with
		Theorem~\ref{thm:main}, because the connecting paths of the theorem are
		permitted to pass through the complement of the genuine-immersion
		subspace (for instance, their terminal map \(r(0)\) has
		\(\Sigma(r(0))=W\)). A vacuum-chain path of Remark~\ref{rem:soliton} can
		lie entirely inside a single one of the two sign sectors: for the
		constant-in-\(t\) vacuum-chain path with \(f\equiv0\), \(a=1\),
		\(c=\pi/2\) and \(L=0.1\), as in Remark~\ref{rem:soliton}, every map on the path has empty
		degeneracy locus and \(\sin>0\) on \(W\), so the whole path lies in
		\(A_+\). Hilbert's theorem (which concerns complete immersions) bears
		neither way on the disconnection.
	\end{remark}
	
	\begin{remark}[what is substantive in Theorem~\ref{thm:main}]\label{rem:substantive}
		For transparency we separate three levels of content in
		Theorem~\ref{thm:main}.
		(i) The assertion that every finite BT chain lies in \(\RRW\), and that the
		union of all BT-generated immersions equals \(\RRW\) (Step~4), is
		\emph{definitional}: since \(\RRW=r(\SSp)\), and \(\BT\) preserves \(\SSp\)
		(Lemma~\ref{lem:bt}), both inclusions reduce to the identity \(\RRW=r(\SSp)\)
		and the trivial-chain representation of each element. It records the
		compatibility of \(\RRW\) with the BT-generated families of \cite{TK2026} but
		is not an independent theorem; in particular, it is not a classification of
		B\"acklund reachability, see Remark~\ref{rem:not-orbits}.
		(ii) Path-connectedness of \(\RRW\) and the Darboux coverage (Steps~2--3 and~5)
		are \emph{light consequences of imported results}: path-connectedness follows
		from the Goursat bijection \(\Psi:\DD\cong\SSp\), the continuity of \(r\)
		(Lemmas~\ref{lem:goursat} and~\ref{lem:imm}), and the convexity of \(\DD\);
		the Darboux coverage follows from the classical Darboux theorem together
		with the extension of axial data. The Hilbert obstruction (Step~6) is the
		classical theorem of \cite{Hilbert1901}.
		(iii) The genuinely new content of the paper is
		Proposition~\ref{prop:kernel} (exact classification of the fibers of \(r\)),
		Theorem~\ref{thm:structure} (the explicit model
		\(\QQ\cong\ker\ell\times S^1\), the homotopy equivalence
		\(\chi:\QQ\to S^1\), and the non-descent of the Goursat contraction), and
		Proposition~\ref{prop:constructive} (constructive signed recovery of the
		normalized Goursat data by a linear ODE system, with the compactness-free
		derivation of the homeomorphism and an alternative derivation of
		Proposition~\ref{prop:kernel}), the latter two requiring
		the matrix computation of Section~\ref{sec:kernel}, the
		functional-analytic work with \(\DD\), and the ODE analysis of
		Section~\ref{sec:constructive}, together with the quantitative
		reconstruction stability (Proposition~\ref{prop:stability} and
		Corollary~\ref{cor:lossless}), the straight-axis
		characterization of the Amsler core relative to the normalized parametrization
		(Proposition~\ref{prop:amsler-axes}),
		and its uniform finite-window degeneracy (Theorem~\ref{thm:amsler-uniform}),
		together with the exact characteristic-axis bending-energy identity
		(Proposition~\ref{prop:amsler-energy}).
	\end{remark}
	
	\begin{remark}[B\"acklund orbits versus the reconstruction quotient]
		\label{rem:not-orbits}
		The quotient \(\QQ=\SSp/2\pi\mathbb Z\) should not be identified with the
		space of B\"acklund orbits. Two distinct equivalence mechanisms are at play.
		(i) A constant \(2\pi\)-shift corresponds to the \emph{identical normalized
			reconstruction}: Proposition~\ref{prop:kernel} identifies the fibers of
		\(r\) with the orbits of the \(2\pi\mathbb Z\)-action, and
		Theorem~\ref{thm:structure} classifies the quotient by this action
		topologically. (ii) \emph{B\"acklund equivalence} means reachability of one
		solution from another by a finite BT chain; a B\"acklund transformation
		generally changes the underlying reconstructed surface, so it does
		\emph{not} preserve the equivalence classes of \(\QQ\) and has no reason to
		interact with the fiber classification of Proposition~\ref{prop:kernel}.
		The assertion that the union of all B\"acklund-generated families equals
		\(\RRW\), with every solution admitted as a seed and zero-length chains
		allowed, is correct but definitional (Step~4 of Theorem~\ref{thm:main};
		Remark~\ref{rem:substantive}(i)). What Theorem~\ref{thm:structure} provides
		is therefore the \emph{quotient topology of the full normalized sine--Gordon
			reconstruction space}, not a classification of B\"acklund reachability
		classes. The latter is a separate research problem; a natural formulation
		is to work directly on \(\QQ\), where, by the reversibility identity
		\(g=\BT_a(f;c)\Rightarrow\BT_a(g;\,f(0,0)+2\pi)=f+2\pi\)
		(Remark~\ref{rem:soliton}), B\"acklund relatedness becomes a symmetric
		relation, as it should for an equivalence relation generated by the pairings.
	\end{remark}
	
	\begin{remark}[sign sectors versus connected components]
		\label{rem:sections-open}
		Proposition~\ref{prop:disconnected} establishes that \(A_+\) and \(A_-\) are
		nonempty, disjoint, and clopen in \(\RRW^{\mathrm{imm}}\), and that no
		continuous path in \(\RRW^{\mathrm{imm}}\) joins them; this is precisely the
		inequality \(\#\pi_0(\RRW^{\mathrm{imm}})\ge2\). It does \emph{not}
		establish that \(A_+\) and \(A_-\) are connected (or path-connected)
		individually: each sector could in principle be disconnected further.
		Accordingly, this paper consistently calls \(A_\pm\) the two
		\emph{sign sectors} of the genuine-immersion space, and reserves the term
		\emph{connected components} for a proven decomposition. Whether each sign
		sector is individually path-connected is a genuine open question; it is
		recorded as future work (Section~\ref{sec:outlook}).
		For the coarser origin-regular subspace
		\(\RRW^{\mathrm{reg},0}\supset\RRW^{\mathrm{imm}}\), however, the
		count of path components is settled: exactly two, both contractible
		(Corollary~\ref{cor:origin-walls}); what remains open is the
		everywhere-regular locus itself.
	\end{remark}
	
	\begin{remark}[soliton endpoints for the B\"acklund chains]\label{rem:soliton}
		For a seed \(h\in\SSp\), let \(\mathcal O_h\subset\SSp\) denote the set of
		all finite BT iterates of \(h\), including \(h\) itself. The Goursat
		contraction of Theorem~\ref{thm:main} terminates at the
		fully degenerate line \(r(0)\). There is a second, structured path
		from any element of a B\"acklund orbit to the reconstruction of the
		corresponding vacuum chain, obtained by applying the Goursat deformation to
		the seed
		\emph{before} the B\"acklund steps. Let \(f\in\SSp\), \(n\ge1\),
		\(a_1,\dots,a_n>0\), \(c_1,\dots,c_n\in\RR\), and
		\(\omega_n=\BT_{a_n}(\cdots\BT_{a_1}(f;c_1)\cdots;c_n)\). Let
		\((\alpha_f,\beta_f)\in\DD\) be the Goursat data of \(f\), put
		\(\omega_t:=\Psi\bigl((1-t)\alpha_f,(1-t)\beta_f\bigr)\) for
		\(t\in[0,1]\), and iterate
		\[
		\omega_t^{(j)}:=\BT_{a_j}\bigl(\omega_t^{(j-1)};c_j\bigr),
		\qquad
		\omega_t^{(0)}:=\omega_t,\qquad j=1,\dots,n .
		\]
		Each \(\omega_t^{(j)}\) lies in \(\SSp\) (Lemma~\ref{lem:bt}), and
		\(\omega_t^{(j)}(0,0)=c_j\) for every \(t\in[0,1]\), so the path
		remains in the slice \(\{\omega\in\SSp:\ \omega(0,0)=c_n\}\). The
		curve \(t\mapsto r(\omega_t^{(n)})\) is continuous in
		\(C^\infty(W,\RR^3)\) and joins
		\[
		\gamma_{\mathrm{sol}}(0)=r(\omega_0^{(n)})=r(\omega_n),
		\qquad
		\gamma_{\mathrm{sol}}(1)=r(\omega_1^{(n)})
		=r\bigl(\BT_{a_n}(\cdots\BT_{a_1}(0;c_1)\cdots;c_n)\bigr).
		\]
		The endpoint \(\omega_1^{(n)}\) is obtained from the vacuum by the
		same \(n\) B\"acklund steps with parameters \((a_1,\dots,a_n)\) and
		constants \((c_1,\dots,c_n)\); if all \(c_j\in2\pi\mathbb Z\), then
		\(\omega_1^{(n)}\) is constant, by induction over the steps: a constant
		seed \(g\equiv2\pi k\) is mapped by \(\BT_a(\cdot\,;2\pi m)\) to the
		constant \(2\pi m\), since \(q\equiv2\pi m\) satisfies both BT equations
		(the sine terms vanish: \(\sin\bigl(\pi(m\mp k)\bigr)=0\)), and
		Lemma~\ref{lem:bt} gives uniqueness; hence \(\omega_1^{(n)}\equiv c_n\)
		(a \(2\pi\)-multiple), and its image coincides
		in \(\RRW\) with \(r(0)\) (Proposition~\ref{prop:kernel}). Away from the
		degeneracy locus \(\{\sin\omega_1^{(n)}=0\}\), which may be empty (see
		below), the image is a genuine immersion (Remark~\ref{rem:cuspidal}).
		
		\emph{Reversibility and collapse of endpoints.} The BT equations with the
		normalization \(q(0,0)=c\) are reversible up to the reconstruction
		period: if \(g=\BT_a(f;c)\), then for both signs
		\[
		\BT_a\bigl(g;\,f(0,0)\pm2\pi\bigr)=f\pm2\pi,
		\]
		as one checks by substituting \(q=f\pm2\pi\) into both equations
		\((q+g)_x=-\frac2a\sin\frac{q-g}{2}\), \((q-g)_y=-2a\sin\frac{q+g}{2}\):
		in \((q-g)/2\) the argument of \(\sin\) is shifted by \(\pm\pi\), and in
		\((q+g)/2\) likewise by \(\pm\pi\), which exactly reproduces the
		equations for the pair \((f,g)\); the uniqueness statement of
		Lemma~\ref{lem:bt} then applies. In particular, for the vacuum seed
		\(f\equiv0\), \(\BT_a\bigl(\BT_a(0;c_1);\,2\pi\bigr)\equiv2\pi\), so the
		endpoint of the two-step vacuum chain with \((c_1,2\pi)\) collapses to
		\(r(2\pi)=r(0)\) even when \(c_1\notin2\pi\mathbb Z\): the normalization
		of the constants alone does not prevent collapse, and the endpoint
		\(r(\omega_1^{(n)})\) need not be a nondegenerate surface.
		
		\emph{The singular set of a BT surface may be empty.} A BT-generated
		surface can be a genuine immersion on the entire window. For example, with
		\(L=0.1\), \(f\equiv0\), \(a=1\), \(c=\pi/2\), the one-step transform is
		\[
		q(x,y)=4\arctan\!\bigl(\tan(\pi/8)\,e^{-x-y}\bigr),
		\]
		which satisfies \(1.30<q(x,y)<1.88<\pi\) on
		\(W=[-0.1,0.1]^2\); hence \(\{\sin q=0\}=\varnothing\), so
		\(r(q)\) is a genuine immersion on all of \(W\).
		
		\emph{Intersections of BT-generated families.} The presence of zero-length
		chains (allowed in Theorem~\ref{thm:main}) does not by itself settle the
		intersections of the generated families of distinct seeds: the facts
		\(f\in\mathcal O_f\) and \(g\in\mathcal O_g\) merely show that both families
		are nonempty and imply nothing about \(\mathcal O_f\cap\mathcal O_g\). The
		situation is as follows. (a) Identical seeds: trivial,
		\(\mathcal O_f\cap\mathcal O_f=\mathcal O_f\), since \(\mathcal O_f\)
		contains its own seed. (b) BT-related seeds: if \(g=\BT_a(f;c)\), then
		\(g\in\mathcal O_f\cap\mathcal O_g\); and by the reversibility identity
		\(\BT_a(g;\,f(0,0)+2\pi)=f+2\pi\), so \(f+2\pi\) belongs to both
		\(\mathcal O_f\) (via the two-step chain \(f\mapsto g\mapsto f+2\pi\)) and
		\(\mathcal O_g\) (via the one-step chain \(g\mapsto f+2\pi\)); hence
		\(r(f)=r(f+2\pi)\) (Proposition~\ref{prop:kernel}) lies in the intersection
		of the two images \(r(\mathcal O_f)\cap r(\mathcal O_g)\subset\RRW\). (c) Two
		distinct transforms of a common seed: classical Bianchi permutability
		\cite{Bianchi1902,RogersSchief2002} provides, under the appropriate
		permutability conditions, common descendants. (d) Arbitrary seeds: the finite-chain relation is an equivalence
		relation by the constructive reversibility argument below, so its orbit
		sets are either equal or disjoint; their intersection question is not
		open. What remains open is the classification of the equivalence classes
		and, in the subspace of genuine immersions, whether each of the two sign sectors $A_\pm$ of
		Proposition~\ref{prop:disconnected} (Remark~\ref{rem:sections-open})---the
		path-connectedness of the subspace
		itself is settled negatively there, see Remark~\ref{rem:path-cuspidal}.
		A further observation, linked to (d), is that finite-chain B\"acklund
		reachability is already an equivalence relation on \(\SSp\) itself,
		before any quotient. To verify symmetry constructively, suppose
		\(g=\BT_a(f;c)\). The reversibility identity gives the chain
		\(g\mapsto f+2\pi\). By shift covariance of the BT equations, set
		\(h:=\BT_a(f+2\pi;c+2\pi)=g+2\pi\); applying the negative-shift
		reversibility identity to the pair \(f+2\pi\mapsto h\) gives
		\(h\mapsto f\). Thus
		\[
		g\longmapsto f+2\pi\longmapsto h\longmapsto f
		\]
		is a finite chain reversing the original edge. Reflexivity follows
		from the allowed zero-length chain and transitivity from concatenation.
		The relation of finite-chain BT-reachability on \(\SSp\) is therefore
		an equivalence relation, and the orbits \(\mathcal O_f\) form a genuine
		partition:
		\(\mathcal O_f\cap\mathcal O_g\ne\varnothing\iff\mathcal O_f=\mathcal O_g\).
		What remains open is the classification of the classes, not the
		partition property; the genuine classification of B\"acklund equivalence
		classes on \(\QQ\) is a separate research problem, see
		Remark~\ref{rem:not-orbits}.
		
		\emph{Continuity.} By Lemma~\ref{lem:goursat} the map
		\(t\mapsto\omega_t\) is continuous in every \(C^K\); by Lemma~\ref{lem:bt-lip} each B\"acklund step is locally Lipschitz in the
		\(C^k\)-norms without loss of derivatives, so the
		composition of \(n\) steps gives continuity of
		\(t\mapsto\omega_t^{(n)}\) in every \(C^k\); and Lemma~\ref{lem:imm}
		transports this to \(t\mapsto r(\omega_t^{(n)})\) in every \(C^k\),
		hence into \(C^\infty(W,\RR^3)\).
		
		\emph{What the path does and does not establish.} The path does
		\emph{not} remain in the B\"acklund orbit of \(f\): the seed
		\(\omega_t\) need not be a B\"acklund iterate of \(f\) for any
		\(t\in(0,1)\), and consequently \(r(\omega_t^{(n)})\) need not lie in
		\(r(\mathcal O_f)\). For special \(f\) it may happen that
		\(\omega_{t_0}=\BT_a(f;c)\) for some \(t_0\in(0,1)\), in which case
		\(r(\omega_{t_0}^{(n)})\) belongs to \(r(\mathcal O_f)\);
		this exceptional coincidence does not affect the continuity of the
		path or its endpoints. Thus the path does not describe the orbit
		\(\mathcal O_f\) itself; what it shows is that every element of a
		B\"acklund orbit can be reached, through a continuous path in the
		atlas, from the reconstruction of the vacuum chain with the same
		parameters \(a_j\) and constants \(c_j\); this complements the Goursat
		contraction of Theorem~\ref{thm:main}, whose endpoint \(r(0)\) is fully
		degenerate; the statement concerns the reconstructed maps in \(\RRW\), not
		reachability within the orbit sets \(\mathcal O_f\subset\SSp\), see
		Remark~\ref{rem:not-orbits}. The intersections of the BT-generated images of distinct
		seeds are addressed above. The subspace of genuine immersions is
		disconnected (Proposition~\ref{prop:disconnected}); what remains open is the
		connectedness, in particular the path-connectedness, of each of the two
		sign sectors $A_\pm$ of Proposition~\ref{prop:disconnected}, see
		Remarks~\ref{rem:sections-open} and~\ref{rem:path-cuspidal}.
	\end{remark}
	
	% ============================================================
	\section{Constructive signed recovery of the normalized Goursat data}
	\label{sec:constructive}
	
	The inverse-continuity argument of Theorem~\ref{thm:structure}(v) proceeds
	through derivative estimates, Arzel\`a--Ascoli compactness and a branch
	selection. In this section we record a more constructive route, valid across
	the degeneracy loci \(\{\sin\omega=0\}\) and requiring no division by
	\(\sin\omega\) and no compactness argument: the signed normalized Goursat data
	are recovered from \(r(\omega)\in\RRW\) alone by solving a \emph{linear} ODE
	system along the coordinate axes. Throughout the section the frame
	\((\bm e_1,\bm e_2,\bm e_3)\) is the orthonormal frame of
	Lemma~\ref{lem:4a}(a), attached to the Gauss--Weingarten system
	\eqref{eq:gw} with \(F(0,0)=I\).
	
	\begin{proposition}[constructive signed recovery]
		\label{prop:constructive}
		Let \(r=r(\omega)\in\RRW\) for some \(\omega\in\SSp\), with Goursat data
		\(\alpha(x)=\omega(x,0)\), \(\beta(y)=\omega(0,y)\), \(c:=\omega(0,0)\).
		Then:
		\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
			\item \(e^{\,i\,c}=r_y^{\,1}(0,0)+i\,r_y^{\,2}(0,0)\); in particular the
			quotient angular coordinate \([c]\in S^1\) is read off from \(r\) directly.
			\item \emph{Signed recovery on the \(x\)-axis.} Let
			\(E_2,E_3:[-L,L]\to\RR^3\) be the solution of the linear ODE system
			\[
			E_2{}'=-\bigl\langle r_{xx}(s,0),\,E_2(s)\bigr\rangle\,r_x(s,0)+E_3(s),
			\qquad
			E_3{}'=-E_2(s),
			\]
			with initial conditions \(E_2(0)=(0,1,0)\), \(E_3(0)=(0,0,1)\). Then
			\(E_2(s)=\bm e_2(s,0)\), \(E_3(s)=\bm e_3(s,0)\), and
			\[
			\alpha(x)-\alpha(0)
			=-\int_{0}^{x}\bigl\langle r_{xx}(s,0),\,E_2(s)\bigr\rangle\,ds
			=\int_{0}^{x}\omega_x(s,0)\,ds .
			\]
			\item \emph{Signed recovery on the \(y\)-axis.} Put
			\(V:=-\sin\omega\,\bm e_1+\cos\omega\,\bm e_2\) (so \(r_{yy}=\omega_yV\),
			\(|V|=1\)). Let \(W_2,W_3:[-L,L]\to\RR^3\) be the solution of the linear
			ODE system
			\[
			W_2{}'=-\bigl\langle r_{yy}(0,s),\,W_2(s)\bigr\rangle\,r_y(0,s)-W_3(s),
			\qquad
			W_3{}'=W_2(s),
			\]
			with initial condition \(W_2(0)=(-r_y^{\,2}(0,0),\,r_y^{\,1}(0,0),\,0)\)
			and \(W_3(0)=(0,0,1)\). Then \(W_2(s)=V(0,s)\), \(W_3(s)=\bm e_3(0,s)\),
			and
			\[
			\beta(y)-\beta(0)
			=\int_{0}^{y}\bigl\langle r_{yy}(0,s),\,W_2(s)\bigr\rangle\,ds
			=\int_{0}^{y}\omega_y(0,s)\,ds .
			\]
			\item Consequently the map
			\[
			\Phi:\RRW\longrightarrow S^1\times\DD_0,\qquad
			r(\omega)\longmapsto\bigl(e^{\,i\,\omega(0,0)},\,
			\omega(\cdot,0)-\omega(0,0),\,\omega(0,\cdot)-\omega(0,0)\bigr),
			\]
			defined by the formulas (i)--(iii) (with \(\DD_0\) as in
			Theorem~\ref{thm:structure}(vi)), coincides with
			\(j\circ\tilde r^{\,-1}\), where \(j:\QQ\to S^1\times\DD_0\) is the
			homeomorphism of Theorem~\ref{thm:structure}(vi); in particular \(\Phi\)
			is continuous in the following finite-order sense: for every \(k\ge2\)
			it is continuous from the \(C^k\)-topology of \(\RRW\) into \(S^1\)
			with the \(C^{k-1}\)-topology of \(\DD_0\) on the data components (the regularity shift established by this recovery
			argument, arising from the second derivatives \(r_{xx}\), \(r_{yy}\)
			in systems (ii)--(iii)); and hence it is continuous in
			the Fr\'echet topology of \(C^\infty(W,\RR^3)\). Theorem~\ref{thm:structure}(v)
			therefore also admits this constructive proof, independent of Arzel\`a--Ascoli
			compactness.
			\item As a further consequence, the fiber classification of
			Proposition~\ref{prop:kernel} admits an alternative derivation: if
			\(r(\omega)=r(\omega')\), then (i)--(iii) applied to the common
			reconstruction yield \(\alpha_{\omega'}-\alpha_\omega\equiv c'-c\) and
			\(\beta_{\omega'}-\beta_\omega\equiv c'-c\) with
			\(e^{\,i\,c'}=e^{\,i\,c}\), i.e.\ \(c'-c\in2\pi\mathbb Z\); hence
			\(\omega'-\omega\equiv2\pi k\) with a constant \(k\in\mathbb Z\).
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		Before the individual steps, two preliminary identities from the
		Gauss--Weingarten system \eqref{eq:gw}. Differentiating \(r_x=\bm e_1\) in
		\(x\) and using \(e_{1x}=-\omega_x\bm e_2\),
		\[
		r_{xx}=e_{1x}=-\omega_x\,\bm e_2,
		\qquad\text{hence}\qquad
		\omega_x=-\bigl\langle r_{xx},\bm e_2\bigr\rangle,
		\]
		because \(|\bm e_2|=1\) (Lemma~\ref{lem:4a}(a)). Similarly, with
		\(V:=-\sin\omega\,\bm e_1+\cos\omega\,\bm e_2\) (a unit vector by orthonormality),
		differentiating \(r_y=\cos\omega\,\bm e_1+\sin\omega\,\bm e_2\) once in
		\(y\) (i.e. \(r\) twice in \(y\)) and using \(\bm e_{1y}=\sin\omega\,\bm e_3\),
		\(\bm e_{2y}=-\cos\omega\,\bm e_3\), one computes
		\[
		r_{yy}
		=\omega_y\bigl(-\sin\omega\,\bm e_1+\cos\omega\,\bm e_2\bigr)
		=\omega_y\,V,
		\qquad\text{hence}\qquad
		\omega_y=\bigl\langle r_{yy},\,V\rangle .
		\]
		Both identities are pointwise on all of \(W\); in particular they remain
		valid on the degeneracy loci \(\{\sin\omega=0\}\) and involve no division by
		\(\sin\omega\).
		
		(i) At \((0,0)\) the frame is \(F(0,0)=I\), so
		\(r_y(0,0)=\cos c\,\bm e_1+\sin c\,\bm e_2=(\cos c,\sin c,0)\); hence
		\(e^{\,i\,c}=r_y^{\,1}(0,0)+i\,r_y^{\,2}(0,0)\).
		
		(ii) Along the axis \(y=0\), the frame equations of \eqref{eq:gw} for
		\(\bm e_2,\bm e_3\) read
		\[
		(\bm e_2)_x=\omega_x\,\bm e_1+\bm e_3,
		\qquad
		(\bm e_3)_x=-\bm e_2 .
		\]
		Substituting \(\omega_x=-\langle r_{xx},\bm e_2\rangle\) and
		\(\bm e_1=r_x\) eliminates the unknown angle derivative entirely, giving the
		linear homogeneous system
		\[
		(\bm e_2)_x=-\bigl\langle r_{xx},\bm e_2\bigr\rangle\,r_x+\bm e_3,
		\qquad
		(\bm e_3)_x=-\bm e_2,
		\]
		whose coefficient matrix is determined by the map \(r\) alone (the
		functions \(s\mapsto r_x(s,0)\) and \(s\mapsto r_{xx}(s,0)\)). Equivalently,
		writing \(Z:=(E_2,E_3)^t\) for the stacked column unknown in
		\(\RR^3\times\RR^3\), the system
		reads \(Z'=A(s)\,Z\) with the known \(2\times2\)-block coefficient matrix
		\[
		A(s)=
		\begin{pmatrix}
			-\,r_x(s,0)\otimes r_{xx}(s,0) & I\\[1mm]
			-I & 0
		\end{pmatrix},
		\]
		a continuous (smooth) coefficient matrix, with
		\(A_{11}(s)=-\,r_x(s,0)\,r_{xx}(s,0)^{\,t}\) the matrix of the linear
		functional \(u\mapsto-\langle r_{xx}(s,0),u\rangle\,r_x(s,0)\), \(A_{12}=I\),
		\(A_{21}=-I\), \(A_{22}=0\). The restriction of the true frame
		\(s\mapsto(\bm e_2(s,0),\bm e_3(s,0))\) is a solution of this initial value
		problem: indeed \(\bm e_2(0,0)=(0,1,0)\) and \(\bm e_3(0,0)=(0,0,1)\) are
		exactly the prescribed initial conditions, since \(F(0,0)=I\). By the
		uniqueness part of the Picard--Lindel\"of theorem for a linear system with
		continuous coefficients, the solution of the initial value problem is
		unique, and therefore \(E_2=\bm e_2|_{y=0}\) and
		\(E_3=\bm e_3|_{y=0}\) on \([-L,L]\). Integrating the pointwise identity
		\(\omega_x=-\langle r_{xx},\bm e_2\rangle\) over the segment
		\(\{y=0\}\) gives
		\[
		\alpha(x)-\alpha(0)=\omega(x,0)-\omega(0,0)
		=\int_0^x\omega_x(s,0)\,ds
		=-\int_0^x\bigl\langle r_{xx}(s,0),\,E_2(s)\bigr\rangle\,ds .
		\]
		
		(iii) Along the axis \(x=0\), put \(V:=-\sin\omega\,\bm e_1+\cos\omega\,\bm e_2\),
		a unit vector. Using \(\bm e_{1y}=\sin\omega\,\bm e_3\) and
		\(\bm e_{2y}=-\cos\omega\,\bm e_3\), differentiation in \(y\) gives, at every
		point of \(\{x=0\}\),
		\begin{multline*}
			V_y
			=-\omega_y\cos\omega\,\bm e_1-\sin\omega\,\bm e_{1y}
			-\omega_y\sin\omega\,\bm e_2+\cos\omega\,\bm e_{2y}\\
			=-\omega_y\bigl(\cos\omega\,\bm e_1+\sin\omega\,\bm e_2\bigr)
			-\bigl(\sin^2\omega+\cos^2\omega\bigr)\,\bm e_3
			=-\omega_y\,r_y-\bm e_3 .
		\end{multline*}
		Substituting \(\omega_y=\langle r_{yy},V\rangle\) eliminates the unknown
		angle derivative, giving the linear homogeneous system
		\[
		V_y=-\bigl\langle r_{yy},\,V\bigr\rangle\,r_y-\bm e_3,
		\qquad
		(\bm e_3)_y=-\sin\omega\,\bm e_1+\cos\omega\,\bm e_2=V,
		\]
		whose coefficient functions \(s\mapsto r_y(0,s)\) and
		\(s\mapsto r_{yy}(0,s)\) are determined by \(r\) alone. The initial data are
		also determined by \(r\): by (i),
		\[
		V(0,0)=-\sin c\,\bm e_1+\cos c\,\bm e_2
		=\bigl(-r_y^{\,2}(0,0),\,r_y^{\,1}(0,0),\,0\bigr),
		\qquad
		\bm e_3(0,0)=(0,0,1).
		\]
		Thus \(W_2,W_3\) as defined in the statement coincide with
		\(V|_{x=0}\) and \(\bm e_3|_{x=0}\) by uniqueness (Picard--Lindel\"of, as in
		(ii)), and integrating \(\omega_y=\langle r_{yy},V\rangle\),
		\[
		\beta(y)-\beta(0)=\omega(0,y)-\omega(0,0)
		=\int_0^y\omega_y(0,s)\,ds
		=\int_0^y\bigl\langle r_{yy}(0,s),\,W_2(s)\bigr\rangle\,ds .
		\]
		
		(iv) \emph{\(\Phi\) is well defined and continuous.} Each ingredient of
		(i)--(iii) is computed from \(r\) alone: the values \(r_y^{\,1}(0,0)\),
		\(r_y^{\,2}(0,0)\) in (i); the coefficient functions and initial conditions
		of the two linear systems in (ii) and (iii); and the integrals against
		\(r_{xx}(s,0)\), \(r_{yy}(0,s)\). Hence \(\Phi(r)\) depends only on the map
		\(r\in\RRW\), not on the choice of the representative \(\omega\): this is
		precisely the well-definedness of \(\Phi\).
		Continuity: fix \(k\ge2\) and let \(r^{(n)}\to r=r(\omega)\) in
		\(C^k(W,\RR^3)\). The coefficient functions of the two systems in
		(ii)--(iii) involve \(r_x\), \(r_{xx}\) (respectively \(r_y\), \(r_{yy}\))
		and the bilinear terms \(\langle\cdot,\cdot\rangle\,r_x\); since
		\(r^{(n)}\to r\) in \(C^k\), these coefficients converge in the
		\(C^{k-2}\)-norm on \([-L,L]\) --- the second derivatives \(r_{xx}\),
		\(r_{yy}\) entering the systems force the loss of two orders here, so the
		correct chain is
		\(r^{(n)}\to r\) in \(C^k\) \(\Rightarrow\) coefficients in \(C^{k-2}\)
		\(\Rightarrow\) frames in \(C^{k-1}\): by the standard continuous
		dependence of the fundamental matrix of a linear ODE on its coefficients
		(for instance via the Peano--Baker series, which converges in the
		\(C^0\)-norm of the coefficients locally uniformly in \(s\), followed by
		differentiating the systems, whose coefficients are then one order
		lower and whose solutions gain one order back), we get
		\(E_2^{(n)}\to E_2\), and the same for \(W_2\), in the
		\(C^{k-1}\)-norm on \([-L,L]\). Passing to the limit under the
		integrals, the integrands \(\langle r_{xx}^{(n)},E_2^{(n)}\rangle\) (and
		the \(y\)-analogue) converge in \(C^{k-2}\), hence
		\(\Phi(r^{(n)})\to\Phi(r)\) with \(e^{\,i\,c^{(n)}}\to e^{\,i\,c}\) in
		\(S^1\) and the two data components converging in the
		\(C^{k-1}\)-topology on \(\DD_0\) (the trace topology of finite order
		\(k-1\), i.e. the regularity shift established by this recovery argument relative to the
		\(C^k\)-convergence of \(r^{(n)}\), which reflects the use of the
		second derivatives \(r_{xx}\), \(r_{yy}\) in the recovery). Thus, for
		every \(k\ge2\), \(\Phi\) is continuous from the \(C^k\)-topology of
		\(\RRW\) into \(S^1\) with the \(C^{k-1}\)-topology of \(\DD_0\) on the
		data components; the same argument on higher
		\(k\)'s gives continuity of \(\Phi\) in the Fr\'echet topology. Finally,
		\(\Phi(r(\omega))=(e^{\,i\,c},\alpha-c,\beta-c)=:
		(e^{\,i\,c},a,b)\) by (i)--(iii), which is exactly the
		value of the homeomorphism \(j\) of Theorem~\ref{thm:structure}(vi) at
		\([\omega]\); hence \(\Phi\circ\tilde r=j\), i.e.\ \(\Phi=j\circ\tilde r^{-1}\),
		and \(\Phi\) is the inverse of
		the homeomorphism \((c,a,b)\mapsto r(\Psi(c+a,c+b))\) of the explicit model
		Theorem~\ref{thm:structure}(vi). Indeed, for \((c,a,b)\in S^1\times\DD_0\),
		\[
		\Phi\bigl(r(\Psi(c+a,c+b))\bigr)=\bigl(e^{\,i\,c},\,a,\,b\bigr),
		\]
		by (i)--(iii) applied to \(r(\Psi(c+a,c+b))\). Consequently
		\(\tilde r^{-1}:\RRW\to\QQ\) is continuous: by the explicit model of
		Theorem~\ref{thm:structure}(vi), whose map
		\(j:\QQ\to S^1\times\DD_0\) is a homeomorphism with proof independent of
		part (v), one has
		\[
		\tilde r^{-1}\;=\;j^{-1}\circ\Phi ,
		\]
		and \(\Phi\) is continuous by the ODE-dependence argument above; hence
		\(\tilde r\) is a homeomorphism onto \(\RRW\). This proves part (v), and
		armed with (iv) also re-proves the explicit model (vi),
		independently of Arzel\`a--Ascoli compactness.
		
		(v) The fiber classification. If \(r(\omega)=r(\omega')\), then
		applying (i)--(iii) to the common reconstruction \(r\):
		\(e^{\,i\,\omega(0,0)}=e^{\,i\,\omega'(0,0)}\), so
		\(\omega'(0,0)-\omega(0,0)=2\pi k\), \(k\in\mathbb Z\); and the functions
		\(\alpha_{\omega'}-\alpha_\omega\), \(\beta_{\omega'}-\beta_\omega\) are
		constant, equal to \(\omega'(0,0)-\omega(0,0)\). Since \(\omega',\omega\)
		have the same shifted Goursat data
		\((\alpha_\omega+2\pi k,\beta_\omega+2\pi k)\), Lemma~\ref{lem:goursat}
		gives \(\omega'=\omega+2\pi k\), whence the alternative derivation of
		Proposition~\ref{prop:kernel}.
	\end{proof}

	\begin{lemma}[quantitative Goursat stability]
		\label{lem:goursat-quant}
		For every integer \(k\ge2\) and every \(R>0\) there is a constant
		\(C_G(k,L,R)<\infty\), given by an explicit recursion, with the following
		property. Let \(u_1,u_2\in C^\infty(W)\) solve \(f_{xy}=\sin f\) on \(W\)
		with \(\|u_1\|_{C^k(W)},\|u_2\|_{C^k(W)}\le R\). Put \(v:=u_1-u_2\),
		\(\gamma:=v(0,0)\), \(a_v(x):=v(x,0)-v(0,0)\), \(b_v(y):=v(0,y)-v(0,0)\).
		Then
		\[
		\|v\|_{C^k(W)}
		\le C_G(k,L,R)\,\Bigl(|\gamma|
		+\|a_v\|_{C^k([-L,L])}+\|b_v\|_{C^k([-L,L])}\Bigr).
		\]
	\end{lemma}
	
	\begin{proof}
		Write \(p(x):=v(x,0)=\gamma+a_v(x)\), \(q(y):=v(0,y)=\gamma+b_v(y)\), and
		\[
		D:=|\gamma|+\|a_v\|_{C^k([-L,L])}+\|b_v\|_{C^k([-L,L])},
		\]
		so that \(\|p\|_{C^m([-L,L])},\|q\|_{C^m([-L,L])}\le D\) for every
		\(m\le k\). By the integral form of the Goursat problem (as in
		Remark~\ref{rem:generator}), and setting
		\[
		m(x,y):=\frac{\sin u_1(x,y)-\sin u_2(x,y)}{v(x,y)}
		=\int_0^1\cos\bigl(u_2(x,y)+\tau\,v(x,y)\bigr)\,d\tau ,
		\]
		(a \(C^\infty\) function on \(W\), well defined by the second
		expression even at the zeros of \(v\)), the difference \(v\) satisfies
		the \emph{linear} equation
		\[
		v_{xy}=m(x,y)\,v,\qquad |m|\le1\ \text{on }W,
		\]
		whose integral form on each closed quadrant of \(W\) is
		\[
		v(x,y)=p(x)+q(y)-\gamma
		+\int_0^{|x|}\!\!\int_0^{|y|}\sigma_x\sigma_y\,
		m(\sigma_xs,\sigma_yt)\,v(\sigma_xs,\sigma_yt)\,dt\,ds ,
		\]
		with signs \(\sigma_x=\operatorname{sgn}x\), \(\sigma_y=\operatorname{sgn}y\)
		fixed per quadrant and nonnegative integration lengths
		\(|x|\le L\), \(|y|\le L\); after reflecting the quadrant
		(\(\tilde v(s,t):=v(\sigma_xs,\sigma_yt)\), and
		\(\tilde m(s,t):=\sigma_x\sigma_y
		m(\sigma_xs,\sigma_yt)\), so \(\tilde v_{st}=\tilde m\tilde v\) and
		\(|\tilde m|\le1\)), only the nonnegative integration form occurs below.
		
		\emph{Step 1: the zeroth-order estimate.} Since \(|\tilde m|\le1\),
		\[
		|\tilde v(s,t)|\le D+\int_0^{s}\!\!\int_0^{t}|\tilde v|\,dt'\,ds',
		\]
		and iterating this double Volterra inequality gives
		\[
		|\tilde v(s,t)|\le D\sum_{n=0}^{\infty}\frac{(st)^n}{(n!)^2}\le e^{L^2}D ,
		\]
		so \(\|v\|_{C^0(W)}\le G_0D\) with \(G_0:=e^{L^2}\).
		
		\emph{Step 2: uniform \(C^j\)-bounds on the coefficient.} Since
		\(\|u_1\|_{C^k},\|u_2\|_{C^k}\le R\), every convex combination
		\(u_2+\tau v=(1-\tau)u_2+\tau u_1\) is bounded in \(C^k\) uniformly in
		\(\tau\in[0,1]\). Standard product and composition (Fa\`a di Bruno)
		estimates therefore yield constants \(M_j(R)\), depending only on \(j\)
		and \(R\) and \emph{not} on \(v\), such that
		\[
		\|m\|_{C^j(W)}\le M_j(R),\qquad 0\le j\le k-1,
		\]
		and we may take \(M_0=1\).
		
		\emph{Step 3: pure derivatives.} For every \(i\ge1\), integrating
		\(\tilde v_{st}=\tilde m\,\tilde v\) in \(t\) and differentiating
		\(i-1\) times in \(s\) (note: exactly \(i-1\) times, not \(i\)) gives,
		for fixed \(s\),
		\[
		\partial_s^{\,i}\tilde v(s,t)=\partial_s^{\,i}p(\sigma_xs)
		+\int_0^{t}\partial_s^{\,i-1}\bigl(\tilde m\,\tilde v\bigr)(s,t')\,dt' ,
		\]
		hence, by the Leibniz rule (\(2^{\,i-1}\) terms) and
		\(\|\tilde m\|_{C^{\,i-1}}\le M_{i-1}(R)\),
		\[
		\|\partial_s^{\,i}\tilde v\|_{C^0}
		\le D+L\,2^{\,i-1}M_{i-1}(R)\,\|\tilde v\|_{C^{\,i-1}} .
		\]
		No derivative of \(\tilde v\) of order \(i\) enters the integral: the
		top-order unknown does not appear on the right-hand side. The same
		estimate holds with the roles of \(s\) and \(t\) exchanged (with
		\(\partial_t^{\,i}q\) in place of \(\partial_s^{\,i}p\)).
		
		\emph{Step 4: mixed derivatives.} For \(a,b\ge1\), \(a+b=i\),
		differentiating \(\tilde v_{st}=\tilde m\,\tilde v\) exactly \(a-1\)
		times in \(s\) and \(b-1\) times in \(t\) gives
		\[
		\partial_s^{\,a}\partial_t^{\,b}\tilde v
		=\partial_s^{\,a-1}\partial_t^{\,b-1}\bigl(\tilde m\,\tilde v\bigr),
		\]
		whose right-hand side involves derivatives of total order at most
		\(i-2\); hence, by the Leibniz rule
		(\(\sum_{\alpha+a'+\beta+b'=i-2}\) terms, bounded by
		\(2^{\,i-2}\,M_{i-2}(R)\)),
		\[
		\|\partial_s^{\,a}\partial_t^{\,b}\tilde v\|_{C^0}
		\le 2^{\,i-2}\,M_{i-2}(R)\,\|\tilde v\|_{C^{\,i-2}} .
		\]
		
		\emph{Step 5: the recursion.} With the maximum convention for the
		\(C^k\)-norm, define \(G_0=e^{L^2}\),
		\(G_1=\max\{G_0,\ 1+L\,G_0\}\), and for \(2\le i\le k\)
		\[
		G_i=\max\Bigl\{\,G_{i-1},\
		1+L\,2^{\,i-1}M_{i-1}(R)\,G_{i-1},\
		2^{\,i-2}M_{i-2}(R)\,G_{i-2}\,\Bigr\}.
		\]
		Induction over \(i=0,\dots,k\) (Steps 3--4 bound every derivative of
		order \(i\) by \(D\) times a constant involving only \(G_{i-1}\) and
		\(G_{i-2}\)) yields \(\|v\|_{C^i(W)}\le G_iD\) for all \(i\le k\). With
		\(C_G(k,L,R):=G_k\) the lemma follows.
	\end{proof}
	
	\begin{proposition}[quantitative stability of the reconstruction]
		\label{prop:stability}
		For every integer \(k\ge2\) and every \(R>0\) there are constants
		\(C_i(k,L,R)\), \(C_f(k,L,R)<\infty\), given by explicit recursions,
		such that the following holds.
		\emph{(i) Inverse estimate.} For all \(\omega,\omega'\in\SSp\) with
		\[
		\max\bigl(\|r(\omega)\|_{C^{k+1}(W)},\,\|r(\omega')\|_{C^{k+1}(W)}\bigr)\le R
		\]
		one has
		\[
		\rho_k([\omega],[\omega'])
		\;\le\;
		C_i(k,L,R)\,\|r(\omega)-r(\omega')\|_{C^{k+1}(W,\RR^3)} ,
		\]
		where \(\rho_k\) is the metric on \(\QQ\)
		\[
		\rho_k([\omega],[\omega']):=\max\Bigl(
		\bigl|e^{\,i\,\omega(0,0)}-e^{\,i\,\omega'(0,0)}\bigr|,
		\ \|a_\omega-a_{\omega'}\|_{C^k([-L,L])},
		\ \|b_\omega-b_{\omega'}\|_{C^k([-L,L])}
		\Bigr),
		\]
		with \(a_\omega(x)=\omega(x,0)-\omega(0,0)\),
		\(b_\omega(y)=\omega(0,y)-\omega(0,0)\); \(\rho_k\) is indeed a metric, as
		the pullback by the injection \(j\) of Theorem~\ref{thm:structure}(vi) of
		the max-metric on \(S^1\times\DD_0\).
		\emph{(ii) Direct estimate.} For all \(\omega,\omega'\in\SSp\) with
		\(\max(\|r(\omega)\|_{C^{k+1}(W)},\|r(\omega')\|_{C^{k+1}(W)})\le R\) one has
		\[
		\|r(\omega)-r(\omega')\|_{C^{k-1}(W,\RR^3)}
		\;\le\;
		C_f(k,L,R)\,\rho_k([\omega],[\omega']) .
		\]
		\emph{(iii)} On subsets bounded in the reconstruction \(C^{k+1}\)-norm,
		(i) gives the inverse estimate at matched order \(C^{k+1}\), while (ii)
		gives the coarser direct estimate at order \(C^{k-1}\). The sharper
		matched-scale direct estimate at order \(C^{k+1}\), under the aligned
		source \(C^k\)-bounds, is proved separately in
		Corollary~\ref{cor:lossless}; Lemma~\ref{lem:derivative-recovery}
		provides these source bounds from reconstruction bounds on the
		fundamental slice. Together they yield a bi-Lipschitz equivalence at the
		matched \(C^{k+1}\)-scale on the bounded subsets specified in Corollary
		\ref{cor:lossless} and (O3). The optimality of constants and removal of
		boundedness hypotheses remain open.
	\end{proposition}
	
	\begin{proof}
		Fix \(\omega,\omega'\) as in (i), put \(\delta:=r(\omega)-r(\omega')\)
		and \(\hat R:=\max(\|r(\omega)\|_{C^{k+1}},\|r(\omega')\|_{C^{k+1}})\le R\).
		Norms of restrictions of \(\delta\) to the coordinate axes are bounded by
		the \(C^{k+1}\)-norm on \(W\). Throughout, \((E_2,E_3)\) and
		\((W_2,W_3)\) are the axis systems of
		Proposition~\ref{prop:constructive}(ii)--(iii), and \(Z:=(E_2,E_3)\),
		\(\widehat Z:=Z_{\omega'}\) denote the solutions for \(\omega\) and
		\(\omega'\) respectively; we write \(\widehat Z\) rather than
		\(Z_{\omega'}\) so that primes on functions never collide with primes
		indexing the second solution. All Gronwall estimates are stated on
		\([0,L]\); on \([-L,0]\) they are applied after the reflection
		\(\sigma=-s\), so only nonnegative integration lengths occur, as they
		must.
		
		\emph{Step 0: the axis ODE as a linear system; sup-norms of the jets of
			the solutions.}
		On the axis \(y=0\), the system of
		Proposition~\ref{prop:constructive}(ii) reads
		\[
		Z'=A_\omega(s)\,Z,\qquad Z(0)=Z_0:=\bigl((0,1,0),(0,0,1)\bigr),
		\]
		with the \(3\times3\)-block coefficient matrix
		\[
		A_\omega(s)=
		\begin{pmatrix}
			-\,r_x(s,0)\,r_{xx}(s,0)^{\,t} & I\\
			-I & 0
		\end{pmatrix},
		\qquad
		A_{\omega'}(s)=
		\begin{pmatrix}
			-\,r'_x(s,0)\,r'_{xx}(s,0)^{\,t} & I\\
			-I & 0
		\end{pmatrix},
		\]
		equipped with the norm \(\|(V,W)\|:=|V|+|W|\) on
		\(\RR^3\oplus\RR^3\), for which \(\|Z_0\|=2\) and every operator norm is
		the square-matrix norm. The upper-left \(3\times3\) block
		\(-r_x(s,0)r_{xx}(s,0)^{t}\) is the rank-one derivative block; the off-diagonal
		blocks are the constant matrices \(I\) and \(-I\). Its entries involve only the first two
		\(x\)-derivatives of \(r\), restricted to the axis; hence
		\(\|A_\omega\|_{C^0([-L,L])}\le \hat R^2+2\) (the \(I\)-blocks
		contribute \(1\) each, the rank-one block at most
		\(\|r_x\|\,\|r_{xx}\|\)). Let \(U_\omega\), \(U_{\omega'}\) be the
		fundamental matrices of the two systems, \(U(0)=I\). By the
		Peano--Baker series, for \(\phi\in\{\omega,\omega'\}\),
		\[
		\|U_\phi(s)\|\le\exp\!\bigl(L(\hat R^2+2)\bigr)=:E_0
		\qquad(s\in[-L,L]),
		\]
		and, since \(Z(s)=U_\omega(s)Z_0\), \(\widehat Z(s)=U_{\omega'}(s)Z_0\),
		\[
		\|Z(s)\|,\ \|\widehat Z(s)\|\le B_0:=2\,E_0 .
		\]
		\emph{Higher derivatives.} Applying the Leibniz rule
		\(j\) times to the identity \(Z'=A_\omega Z\) gives the pointwise
		\emph{algebraic} recursion, valid for every \(s\in[-L,L]\) and every
		\(j\ge0\):
		\begin{equation}
			\label{eq:gq-jet}
			Z^{(j+1)}=\sum_{i=0}^{j}\binom{j}{i}\,A_\omega^{(i)}\,Z^{(j-i)} .
		\end{equation}
		The coefficient derivatives satisfy, for \(0\le i\le k-1\) (only the
		rank-one block contributes; the constant \(I\)-blocks differentiate to
		zero for \(i\ge1\)),
		\[
		A_\phi^{(i)}(s)
		=-\sum_{l=0}^{i}\binom{i}{l}\,
		r^{(1+l)}(s,0)\,\bigl(r^{(2+i-l)}(s,0)\bigr)^{t}
		\quad(\phi=\omega,\omega'),
		\]
		so that, using \(\|r^{(m)}(s,0)\|_{\RR^3}\le\hat R\) for \(m\le k+1\)
		and \(\sum_l\binom{i}{l}=2^i\),
		\[
		\|A_\phi\|_{C^0}\le\hat R^2+2,\qquad
		\|A_\phi^{(i)}\|_{C^0}\le2^{\,i}\,\hat R^2\ \ (1\le i\le k-1).
		\]
		Define recursively
		\[
		\alpha_0:=\hat R^2+2,\qquad
		\alpha_i:=2^{\,i}\hat R^2\ (i\ge1),\qquad
		B_{j+1}:=\sum_{i=0}^{j}\binom{j}{i}\,\alpha_i\,B_{j-i}\ \ (0\le j\le k-1).
		\]
		Then \eqref{eq:gq-jet} and induction over \(j\) give, for
		\(\phi=\omega,\omega'\) and all \(0\le j\le k\),
		\[
		\|Z_\phi^{(j)}\|_{C^0([-L,L])}\le B_j .
		\]
		No property of the derivatives of the initial data is used; only the
		sup-norm recursion \eqref{eq:gq-jet} enters.
		
		\emph{Step 1: the difference equation and its jet recursion.} Put
		\(w:=Z-\widehat Z\) and \(\Delta A:=A_\omega-A_{\omega'}\); then
		\(w(0)=0\) (the initial data are the same on the \(x\)-axis) and
		\[
		w'=A_\omega\,w+\Delta A\,\widehat Z .
		\]
		Applying the Leibniz rule \(j\) times and rearranging exactly as in
		\eqref{eq:gq-jet} gives, for every \(s\) and \(j\ge0\),
		\begin{equation}
			\label{eq:gq-wjet}
			w^{(j+1)}=\sum_{i=0}^{j}\binom{j}{i}\Bigl[
			A_\omega^{(i)}\,w^{(j-i)}
			+(\Delta A)^{(i)}\,\widehat Z^{(j-i)}\Bigr].
		\end{equation}
		The coefficient difference satisfies, for \(0\le i\le k-1\), by the same
		Leibniz expansion and the two-term split
		\((fg)-(f'g')=(f-f')g+f'(g-g')\),
		\[
		\|\Delta A^{(i)}\|_{C^0}
		\le2^{\,i}\,\hat R\,\|\delta\|_{C^{i+1}(axis)}
		+2^{\,i}\,\hat R\,\|\delta\|_{C^{i+2}(axis)}
		\le2^{\,i+1}\,\hat R\,\|\delta\|_{C^{i+2}(W)} ,
		\]
		which is meaningful since \(i+2\le k+1\).
		\emph{Claim.} For every \(0\le j\le k-1\),
		\[
		\|w^{(j)}\|_{C^0([-L,L])}\le D_j(\hat R)\,\|\delta\|_{C^{j+2}(W)}
		\qquad(*),
		\]
		where \(D_j=D_j(L,\hat R)\) is given by the explicit recursion below and
		involves only \(L\), the \(\alpha_i\), the \(B_i\) and powers of
		\(2\hat R\).
		\emph{Proof of the Claim.} For \(j=0\): Gronwall applied to
		\(w'=A_\omega w+\Delta A\,\widehat Z\), \(w(0)=0\), gives
		\[
		\|w\|_{C^0}\le E_0\cdot L\cdot\|\Delta A\|_{C^0}\,\|\widehat Z\|_{C^0}
		\le E_0\,L\,\bigl(2\hat R\,\|\delta\|_{C^2}\bigr)\,B_0
		=:D_0\,\|\delta\|_{C^2},
		\qquad D_0=2E_0\,L\,\hat R\,B_0,
		\]
		where the estimate \(\|\Delta A\|_{C^0}\le2\hat R\,\|\delta\|_{C^2}\)
		proved above (the case \(i=0\) of the coefficient-difference bound) was
		used, preserving the required proportionality to \(\|\delta\|\).
		For \(j\ge1\): assume \((*)\) for all \(0\le j-l\), i.e.\ the
		bounds \(D_0,\dots,D_{j-1}\) are constructed; then by
		\eqref{eq:gq-wjet}, pointwise in \(s\),
		\[
		|w^{(j)}(s)|
		\le\sum_{i=0}^{j-1}\binom{j-1}{i}
		\Bigl(\alpha_i\,D_{j-1-i}\,\|\delta\|_{C^{j-i+1}}
		+2^{\,i+1}\hat R\,B_{j-1-i}\,\|\delta\|_{C^{i+2}}\Bigr),
		\]
		where \((*)\) bounds \(w^{(j-1-i)}\) (all orders \(\le j-1\)),
		Step 0 bounds \(\widehat Z^{(j-1-i)}\), and the \(\delta\)-norms are
		dominated by \(\|\delta\|_{C^{j+2}(W)}\) since
		\(j-i+1,\ i+2\le j+2\) for \(0\le i\le j-1\). Define the constants by the explicit, pair-independent recurrence
		\[
		D_j:=\sum_{i=0}^{j-1}\binom{j-1}{i}
		\left(\alpha_iD_{j-1-i}+2^{i+1}\widehat R B_{j-1-i}\right),
		\qquad j\ge1.
		\]
		Then the preceding estimate gives \((*)\) for \(j\) by induction. Again, no assumption on the derivatives
		\(w^{(j)}(0)\) is made or needed: only \(w(0)=0\) enters (via the
		Gronwall step), and the recursion is purely algebraic and pointwise.
		\emph{What changes on the \(y\)-axis is exactly this initial value; see
			Step 3.}
		
		\emph{Step 2: the \(x\)-axis data.} Put
		\(g(s):=\langle r_{xx}(s,0),\,E_2(s)\rangle\) (so \(g=-\omega_x(\cdot,0)\)
		on the axis, Proposition~\ref{prop:constructive}(ii)) and
		\(g'\) for \(\omega'\) analogously. Since
		\(g-g'=\langle\delta_{xx}(\cdot,0),E_2\rangle
		+\langle r_{xx}'(\cdot,0),\,w_{E_2}\rangle\), where
		\(w_{E_2}\) is the \(E_2\)-block of \(w\), differentiating \(p\) times
		(\(0\le p\le k-1\)) with the Leibniz rule and pulling the constants of
		Step 0 and of the Claim out of the sum yields
		\[
		\bigl|\bigl(g-g'\bigr)^{(p)}\bigr|
		\le\sum_{i=0}^{p}\binom{p}{i}
		\Bigl(\|\delta_{xx}^{(i)}\|_{C^0(axis)}\,\|E_2^{(p-i)}\|_{C^0}
		+\|r_{xx}'^{(i)}\|_{C^0(axis)}\,\|w_{E_2}^{(p-i)}\|_{C^0}\Bigr)
		\]
		\[
		\le\sum_{i=0}^{p}\binom{p}{i}
		\Bigl(\|\delta\|_{C^{i+2}(W)}\,B_{p-i}
		+\hat R\,D_{p-i}\,\|\delta\|_{C^{\,p-i+2}(W)}\Bigr)
		\le C_x(\hat R)\,\|\delta\|_{C^{p+2}(W)}
		\]
		with \(C_x=C_x(L,\hat R,k)\) (a polynomial in \(L,\hat R,B_0\) and the
		\(D_j\)'s), since \(i+2,\,p+2\le k+1\) and \(p-i\le k-1\). Therefore
		\(\|g-g'\|_{C^{k-1}([-L,L])}\le C_x\,\|\delta\|_{C^{k+1}(W)}\).
		Integrating the recovery formula of
		Proposition~\ref{prop:constructive}(ii),
		\[
		(a_\omega-a_{\omega'})(x)
		=\bigl(\omega(x,0)-\omega(0,0)\bigr)
		-\bigl(\omega'(x,0)-\omega'(0,0)\bigr)
		=-\int_0^x\bigl(g-g'\bigr)(s)\,ds ,
		\]
		hence, for every \(0\le m\le k\), since \((a_\omega-a_{\omega'})^{(m)}
		=-(g-g')^{(m-1)}\) for \(m\ge1\) and the integration length is
		\(|x|\le L\),
		\(\|a_\omega-a_{\omega'}\|_{C^k([-L,L])}\le(1+L)\,
		\|g-g'\|_{C^{k-1}}\le(1+L)\,C_x\,\|\delta\|_{C^{k+1}(W)}\).
		
		\emph{Step 3: the \(y\)-axis data; the initial value is not fixed.} The
		system for \((W_2,W_3)\) of Proposition~\ref{prop:constructive}(iii) has
		the same block structure (with signs adapted):
		\(\widetilde Z':=\widetilde A_{\omega}(s)\,\widetilde Z\) with
		\(\widetilde Z:=(W_2,W_3)\) and
		\[
		\widetilde A_\omega(s)=
		\begin{pmatrix}
			-\,r_y(0,s)\,r_{yy}(0,s)^{\,t} & -I\\
			I & 0
		\end{pmatrix},
		\qquad
		\|\widetilde A_\omega^{(i)}\|_{C^0}\le2^{\,i}\hat R^2\ (i\ge1),
		\quad
		\|\widetilde A_\omega\|_{C^0}\le\hat R^2+2,
		\]
		and the recovery formula
		\(h:=\langle r_{yy}(0,s),\,W_2(s)\rangle=\omega_y(0,\cdot)\),
		\[
		(b_\omega-b_{\omega'})(y)
		=\int_0^y\bigl(h-h'\bigr)(s)\,ds ,
		\]
		with the \emph{positive} sign, exactly as in
		Proposition~\ref{prop:constructive}(iii). Crucially, and unlike on the
		\(x\)-axis, the initial condition is \emph{not} independent of the
		reconstruction:
		\(W_2(0)=\bigl(-r_y^{\,2}(0,0),\,r_y^{\,1}(0,0),\,0\bigr)\), so for the
		difference \(\widetilde w:=\widetilde Z-\widehat{\widetilde Z}\)
		(\(\widetilde Z:=(W_2,W_3)\)),
		\[
		\widetilde w(0)
		=\Bigl(-\delta_y^{\,2}(0,0),\ \delta_y^{\,1}(0,0),\ 0;\ 0,0,0\Bigr),
		\qquad
		\|\widetilde w(0)\|\le2\,\|\delta\|_{C^{1}(W)} ,
		\]
		($W_3(0)=(0,0,1)$ is the same for both, only the \(W_2\)-entry
		differs). The Gronwall estimate therefore carries the initial-value
		term:
		\[
		\begin{aligned}
		\|\widetilde w(s)\|
		&\le E_0\Bigl(\|\widetilde w(0)\|
		+L\,\|\Delta\widetilde A\|_{C^0}\,\|\widehat{\widetilde Z}\|_{C^0}\Bigr)\\
		&\le E_0\Bigl(2\|\delta\|_{C^{1}}
		+L\,(2\hat R)\,B_0\|\delta\|_{C^{2}}\Bigr)\\
		&\le E_0\bigl(2+2L\hat R B_0\bigr)\|\delta\|_{C^2(W)}
		=:\widetilde D_0\,\|\delta\|_{C^2(W)},\\
		\widetilde D_0&=E_0\bigl(2+2L\hat R B_0\bigr).
		\end{aligned}
		\]
		for \(s\in[0,L]\), and by reflection likewise on \([-L,0]\). The higher
		derivatives are handled by the purely algebraic jet recursion
		\[
		\widetilde w^{(j+1)}=\sum_{i=0}^{j}\binom{j}{i}\Bigl[
		\widetilde A_\omega^{(i)}\,\widetilde w^{(j-i)}
		+(\Delta\widetilde A)^{(i)}\,
		\widehat{\widetilde Z}^{(j-i)}\Bigr]
		\]
		— obtained by differentiating
		\(\widetilde w'=\widetilde A_\omega\widetilde w
		+\Delta\widetilde A\,\widehat{\widetilde Z}\) with the Leibniz rule and
		centering all terms as in \eqref{eq:gq-wjet} — with bounds
		\(\|\widehat{\widetilde Z}^{(j)}\|\le B_j\) as in Step 0 and
		\(\|\Delta\widetilde A^{(i)}\|\le2^{\,i+1}\hat R\|\delta\|_{C^{i+2}}\).
		For \(j\ge1\), define the y-axis constants by the same explicit
		recurrence, with the initial value \(\widetilde D_0\) above:
		\[
		\widetilde D_j:=\sum_{i=0}^{j-1}\binom{j-1}{i}
		\left(\alpha_i\widetilde D_{j-1-i}+2^{i+1}\widehat R B_{j-1-i}\right),
		\qquad j\ge1.
		\]
		Induction over \(j\le k-1\) gives these constants with
		\[
		\|\widetilde w^{(j)}\|_{C^0([-L,L])}
		\le\widetilde D_j\,\|\delta\|_{C^{j+2}(W)} ,
		\]
		where on the right the \(C^{j+2}\)-norm dominates both
		\(\|\delta\|_{C^1}\) and the coefficient-difference norms. With
		\(h-h'=\langle\delta_{yy}(0,\cdot),W_2\rangle
		+\langle r_{yy}'(0,\cdot),\,\widetilde w_{W_2}\rangle\) (the \(W_2\)-block
		of \(\widetilde w\)), the Leibniz-rule estimate of Step 2 gives
		\(\|h-h'\|_{C^{k-1}}\le C_y(\hat R)\|\delta\|_{C^{k+1}(W)}\) with
		\(C_y=C_y(L,\hat R,k)\) of the same explicit type, and hence
		\[
		\|b_\omega-b_{\omega'}\|_{C^k([-L,L])}
		\le(1+L)\,C_y\,\|\delta\|_{C^{k+1}(W)} .
		\]
		
		\emph{Step 4: the angular component.} By
		Proposition~\ref{prop:constructive}(i), \(e^{\,i\,c}=r_y^{\,1}(0,0)
		+i\,r_y^{\,2}(0,0)\), and on every reconstruction in \(\RRW\) the vector
		\(r_y(0,0)\) has zero third component (it lies in the plane spanned by
		\(e_1(0,0),e_2(0,0)\), both orthogonal to \(e_3(0,0)\)). Hence
		\[
		\bigl|e^{\,i\,\omega(0,0)}-e^{\,i\,\omega'(0,0)}\bigr|
		=\bigl|r_y(0,0)-r_y'(0,0)\bigr|
		=\bigl|\delta_y(0,0)\bigr|
		\le\|\delta\|_{C^{1}(W)} ;
		\]
		indeed, by the common initial frame \(F(0,0)=I\),
		\(r_y(0,0)=(\cos\omega(0,0),\,\sin\omega(0,0),\,0)\) and similarly for
		\(\omega'\), so the third components vanish for both.
		
		\emph{Step 5: conclusion of (i).} Combining Steps 2--4,
		\[
		\rho_k([\omega],[\omega'])
		\le C_i(k,L,\hat R)\,\|\delta\|_{C^{k+1}(W,\RR^3)} ,
		\]
		with
		\(C_i:=\max\bigl(1,\ (1+L)C_x,\ (1+L)C_y\bigr)\), a polynomial in
		\(L,\hat R\) and \(B_0(L,\hat R)=2e^{L(\hat R^2+2)}\); as \(\hat R\le R\),
		this proves (i).
		
		\emph{Step 6: proof of (ii).} Choose aligned representatives. Pick the
		unique \(u\in[\omega]\) with \(u(0,0)\in(-\pi,\pi]\) (uniqueness is
		exact: congruent values differ by \(2\pi\mathbb Z\), and the
		half-open interval \((-\pi,\pi]\) contains exactly one representative of
		each class), and then the representative
		\(u'\in[\omega']\) with \(u'(0,0)\in(u(0,0)-\pi,\,u(0,0)+\pi]\) (again
		exactly one such representative exists); then
		\(|u'(0,0)|\le|u(0,0)|+\pi\le2\pi\), so
		\(\|u\|_{C^k},\|u'\|_{C^k}\le\Psi_k(\hat R)+2\pi=:\hat R_k\)
		(Lemma~\ref{lem:derivative-recovery}, case \(m=0\) and the induction; both
		representatives remain in \(\SSp\), and
		\(r(u)=r(\omega)\), \(r(u')=r(\omega')\)). Also
		\[
		|u'(0,0)-u(0,0)|\le\frac{\pi}{2}\,
		\bigl|e^{\,i\,u(0,0)}-e^{\,i\,u'(0,0)}\bigr|
		=\frac{\pi}{2}\,
		\bigl|e^{\,i\,\omega(0,0)}-e^{\,i\,\omega'(0,0)}\bigr|,
		\]
		since \(2\sin(t/2)\ge\frac2\pi t\) for \(0\le t\le\pi\) and the
		exponentials are invariant under the shifts. Now, the difference of the
		two \emph{aligned} representatives is controlled on the whole window by
		the quantitative Goursat lemma
		(Lemma~\ref{lem:goursat-quant}, applied to the pair
		\((u,u')\), both of which have \(C^k\)-norm
		\(\le\hat R_k\)): with \(v:=u-u'\),
		\[
		\|u-u'\|_{C^k(W)}
		\le C_G(k,L,\hat R_k)\Bigl(|u'(0,0)-u(0,0)|
		+\|(a_u-a_{u'})\|_{C^k([-L,L])}
		+\|(b_u-b_{u'})\|_{C^k([-L,L])}\Bigr)
		\]
		\[
		\le C_G(k,L,\hat R_k)\Bigl(\frac\pi2+1+1\Bigr)\rho_k([\omega],[\omega']),
		\]
		because \(a_u=a_\omega\), \(a_{u'}=a_{\omega'}\), \(b_u=b_\omega\),
		\(b_{u'}=b_{\omega'}\) (the constant shifts cancel in the normalized
		excesses). Finally
		apply Lemma~\ref{lem:imm} at level \(k-1\) (with the
		\(C^{k}\)-bounds \(\|u\|_{C^k},\|u'\|_{C^k}\le\hat R_k\) entering its
		constant):
		\[
		\|r(\omega)-r(\omega')\|_{C^{k-1}}
		=\|r(u)-r(u')\|_{C^{k-1}}
		\le C_{\mathrm{imm}}\bigl(k-1,L,\hat R_k\bigr)\,\|u-u'\|_{C^{k}(W)},
		\]
		so that, with
		\(C_f(k,L,R):=\bigl(2+\frac\pi2\bigr)\,
		C_G\bigl(k,L,\Psi_k(R)+2\pi\bigr)\,
		C_{\mathrm{imm}}\bigl(k-1,L,\Psi_k(R)+2\pi\bigr)\),
		\[
		\|r(\omega)-r(\omega')\|_{C^{k-1}}
		\le C_f(k,L,R)\,\rho_k([\omega],[\omega']),
		\]
		which is exactly (ii).
		
		\emph{Step 7: conclusions.} (iii) follows from (i) and (ii) directly:
		combining them gives the displayed coarse two-sided chain at the
		\(C^{k-1}\) and \(C^{k+1}\) reconstruction scales. The sharper
		matched-scale direct estimate is proved separately in
		Corollary~\ref{cor:lossless}, which upgrades this to a bi-Lipschitz
		equivalence on bounded subsets with the aligned-source hypotheses stated
		there. The constants \(C_i\), \(C_f\) are constructive (explicit
		recursions in \(L,\hat R\) and \(B_0,\Psi_k\)), and no step uses
		\(\sin\omega\ne0\), so the estimates are valid across the degeneracy
		loci.
	\end{proof}
	
	% ============================================================
	\begin{lemma}[sharpened frame estimate]\label{lem:frame-sharp}
		Let \(u_1,u_2\in\SSp\) with \(\|u_1\|_{C^k(W)},\|u_2\|_{C^k(W)}\le R\)
		for some \(k\ge1\), and let \(F_1,F_2\) be the corresponding
		Gauss--Weingarten frames of Proposition~\ref{prop:constructive} with
		the common normalization \(F_1(0,0)=F_2(0,0)=I\). Put
		\(D:=F_1-F_2\) and \(\eta:=u_1-u_2\). Then for every \(0\le j\le k\)
		\[
		\|D\|_{C^j(W)}\le C^{\mathrm{fr}}_j(L,R)\,\|\eta\|_{C^j(W)} ,
		\]
		where \(C^{\mathrm{fr}}_j(L,R)\) is explicit and depends only on
		\(j,L,R\) --- in particular with \emph{no loss of derivative}: the frame
		difference of order \(k\) is controlled by the \(C^k\)-norm of the
		angle difference alone.
	\end{lemma}
	
	\begin{proof}
		Write the propagation as \(F_z=F\,M_z(u)\) (\(z\in\{x,y\}\)) and put
		\(\Delta M_z:=M_z(u_1)-M_z(u_2)\); then
		\[
		D_z=D\,M_z(u_1)+F_2\,\Delta M_z .
		\]
		By the Gronwall jet recursion used in the proof of Lemma~22 of the mother document
		\cite{TK2026} (see Lemma~\ref{lem:imm}),
		\(\|F_i\|_{C^j}\le C_j(L,R)\) for \(j\le k\). The coefficient entries
		of \(M_z(\omega)\) involve \(\omega\) and its first characteristic
		derivative (\(\omega_x\) for \(z=x\); \(\sin\omega,\cos\omega\) for
		both), so for \(0\le i\le k-1\)
		\[
		\|\Delta M_z^{(i)}\|_{C^0}\le C_i(L,R)\,\|\eta\|_{C^{\,i+1}(W)} .
		\]
		\emph{Zeroth-order frame estimate.} First propagate along the \(x\)-axis.
		For the fundamental right-propagator \(V_1(s,x)\) of the \(u_1\) system,
		variation of constants gives
		\[
		D(x,0)=\int_0^x F_2(s,0)\,\Delta M_x(s,0)\,V_1(s,x)\,ds.
		\]
		Here \(\Delta M_x=\eta_x A\) for a fixed matrix \(A\). Integrating by
		parts in \(s\) with \(K(s):=F_2(s,0)A V_1(s,x)\) bounds this integral
		by endpoint terms \(|\eta(x,0)|+|\eta(0,0)|\) and
		\(\int_{\min(0,x)}^{\max(0,x)}|\eta(s,0)|\,|K'(s)|\,ds\); the propagator equations and
		the \(C^1\)-bounds on the two solutions bound \(K'\) uniformly by
		\(C(L,R)\). Thus \(\|D(\cdot,0)\|_{C^0}\le C(L,R)\|\eta\|_{C^0(W)}\).
		Propagating next along the \(y\)-direction uses \(M_y\), whose entries
		depend only on \(u\); its difference is bounded pointwise by
		\(C(R)|\eta|\). Variation of constants and Gronwall therefore yield
		\(\|D\|_{C^0(W)}\le C_0(L,R)\|\eta\|_{C^0(W)}\).
		
		\emph{Higher jets.} For a multi-index \(\alpha=(\alpha_x,\alpha_y)\) with
		\(|\alpha|=j\ge1\), choose \(z\in\{x,y\}\) with \(\alpha_z\ge1\) and put
		\(\beta=\alpha-e_z\). Since \(D_z=D\,M_z(u_1)+F_2\,\Delta M_z\), the
		multi-index Leibniz rule gives
		\[
		\partial^\alpha D=\partial^\beta D_z
		=\sum_{\gamma\le\beta}\binom{\beta}{\gamma}
		\Bigl[(\partial^\gamma D)\,(\partial^{\beta-\gamma}M_z(u_1))
		+(\partial^\gamma F_2)\,(\partial^{\beta-\gamma}\Delta M_z)\Bigr],
		\]
		where \(\gamma\le\beta\) is componentwise and
		\(\binom{\beta}{\gamma}=\binom{\beta_x}{\gamma_x}\binom{\beta_y}{\gamma_y}\).
		Only derivatives of \(D\) and \(F_2\) of order at most \(j-1\), and
		derivatives of \(\Delta M_z\) of order at most \(j-1\), occur. Since
		\(\Delta M_x\) depends linearly on \(\eta_x\) and
		\(\Delta M_y\) smoothly on \(\eta\), the latter terms are bounded by
		\(C(L,R)\|\eta\|_{C^j}\); the remaining coefficient derivatives
		are bounded by the stated source \(C^k\)-bounds. Induction from the
		zeroth-order estimate therefore yields
		\(\|D\|_{C^j}\le C^{\mathrm{fr}}_j(L,R)\|\eta\|_{C^j}\) for
		\(j=1,\ldots,k\), as claimed. For a pure derivative the displayed
		sum reduces to the usual binomial Leibniz formula.
	\end{proof}
	
	\begin{corollary}[lossless reconstruction estimate]\label{cor:lossless}
		Under the hypotheses of Lemma~\ref{lem:frame-sharp},
		\[
		\|r(u_1)-r(u_2)\|_{C^{k+1}(W,\RR^3)}
		\le C^{*}(k,L,R)\,\|u_1-u_2\|_{C^k(W)} ,
		\]
		The first estimate holds for \(k\ge1\). The second estimate, which
		uses Proposition~\ref{prop:stability}, is asserted for \(k\ge2\). For
		aligned representatives whose \(C^k\)-norms obey the same source bound
		\(R\),
		\[
		\|r(\omega)-r(\omega')\|_{C^{k+1}(W,\RR^3)}
		\le C_f^{*}(k,L,R)\,\rho_k([\omega],[\omega']) .
		\]
		This source bound is distinct from the reconstruction-space bound in
		Proposition~\ref{prop:stability}(i); on a reconstruction-bounded subset
		it is supplied by Lemma~\ref{lem:derivative-recovery} after aligning
		the angle lifts.
	\end{corollary}
	
	\begin{proof}
		\(r_x=\bm e_1\) is the first column of the frame block \(Q\) of
		\(F\), so every \(x\)-pure derivative \(\partial_x^{a}\Delta r\) with
		\(1\le a\le k+1\) is a derivative
		of order \(a-1\le k\) of \(D\), controlled by
		Lemma~\ref{lem:frame-sharp}. For the remaining derivatives write
		\(r_y=\cos u\,\bm e_1+\sin u\,\bm e_2\) and expand
		\[
		\Delta r_y=(\cos u_1-\cos u_2)\,\bm e_1(u_1)
		+\cos u_2\,\Delta\bm e_1
		+(\sin u_1-\sin u_2)\,\bm e_2(u_1)
		+\sin u_2\,\Delta\bm e_2 :
		\]
		every derivative \(\partial_x^a\partial_y^b\Delta r\) with
		\(a+b\le k+1\), \(b\ge1\), is a derivative of order \(a+b-1\le k\) of
		\(\Delta r_y\), hence a sum of products of derivatives of
		\((\cos u_1-\cos u_2)\), \((\sin u_1-\sin u_2)\) of total order
		\(\le k\) (each bounded by \(\|\eta\|_{C^k}\); derivatives of the
		difference of sines/cosines involve \(\eta^{(m)}\), \(m\le k\)) and
		derivatives of the frame difference of order \(\le k\) (bounded by
		Lemma~\ref{lem:frame-sharp}); quadratic difference terms are absorbed
		into the constant. For the zeroth-order position difference, use
		\(\Delta r(0,0)=0\) and integrate first along the segment from
		\((0,0)\) to \((x,0)\), then from \((x,0)\) to \((x,y)\): the
		first segment is controlled by \(\|D\|_{C^0}\), and on the second
		segment the displayed formula for \(\Delta r_y\) gives a bound by
		\(\|\eta\|_{C^0}+\|D\|_{C^0}\). Thus the full \(C^{k+1}\)-norm,
		including order zero, is controlled by Lemma~\ref{lem:frame-sharp}.
		
		For the second display assume \(k\ge2\), and choose the aligned
		representatives \(u,u'\) from Step~6 of Proposition~\ref{prop:stability}. Their \(C^k\)-norms
		are bounded by the stated source bound, while
		\(a_u=a_\omega\), \(a_{u'}=a_{\omega'}\),
		\(b_u=b_\omega\), and \(b_{u'}=b_{\omega'}\). The angular
		component satisfies
		\[
		|u(0,0)-u'(0,0)|\le\frac{\pi}{2}
		|e^{iu(0,0)}-e^{iu'(0,0)}|.
		\]
		Lemma~\ref{lem:goursat-quant} therefore gives
		\[
		\|u-u'\|_{C^k}
		\le (2+\tfrac{\pi}{2})C_G(k,L,R)
		\rho_k([\omega],[\omega']).
		\]
		Applying the first estimate of this corollary to \(u,u'\), and using
		\(r(u)=r(\omega)\), \(r(u')=r(\omega')\), proves the second
		display with
		\(C_f^*(k,L,R)=(2+\tfrac{\pi}{2})C^*(k,L,R)C_G(k,L,R)\).
		
	\end{proof}

	\section{Structure of the atlas: quotient and homotopy type}\label{sec:structure}
	
	\begin{lemma}[recovery of \(\omega\)-derivatives from the reconstruction]
		\label{lem:derivative-recovery}
		For every integer \(m\ge0\) there is a nondecreasing continuous function
		\(\Psi_m\colon[0,\infty)\to[0,\infty)\) such that, for every
		\(\omega\in\SSp\) with reconstruction \(r=r(\omega)\in\RRW\),
		\[
		\|\omega-\omega(0,0)\|_{C^m(W)}\le\Psi_m\bigl(\|r\|_{C^{m+1}(W,\RR^3)}\bigr)
		\qquad(m\ge1),
		\]
		and
		\[
		\|\omega-\omega(0,0)\|_{C^0(W)}\le\Psi_0\bigl(\|r\|_{C^{2}(W,\RR^3)}\bigr).
		\]
		In particular, whenever \(|\omega(0,0)|\le\pi\) one has
		\(\|\omega\|_{C^m(W)}\le\Psi_m(\|r\|_{C^{m+1}})+\pi\) for \(m\ge1\) and
		\(\|\omega\|_{C^0(W)}\le\Psi_0(\|r\|_{C^2})+\pi\). This applies in
		particular to the fundamental slice
		\(\SSp_0=\{\omega\in\SSp:\ \omega(0,0)\in(-\pi,\pi]\}\) of
		Corollary~\ref{cor:slice}, since \((-\pi,\pi]\subset[-\pi,\pi]\).
	\end{lemma}
	
	\begin{proof}
		\emph{Case \(m=0\).} By Case \(m=1\) below, \(|\omega_x|\le\|r\|_{C^2}\) and
		\(|\omega_y|\le\|r\|_{C^2}\); hence, along the coordinate path
		\((0,0)\to(x,0)\to(x,y)\),
		\[
		|\omega(x,y)-\omega(0,0)|\le 2L\,\|r\|_{C^2(W,\RR^3)}.
		\]
		Hence \(\|\omega-\omega(0,0)\|_{C^0}\le 2L\,\|r\|_{C^2}\) (shift-invariant
		on the left, \(r\)-dependent only on the right). On the slice
		\(\SSp_0\), whose definition \(\omega(0,0)\in(-\pi,\pi]\) implies
		\(|\omega(0,0)|\le\pi\), this yields
		\(\|\omega\|_{C^0}\le 2L\,\|r\|_{C^2}+\pi\). Thus \(\Psi_0(t):=2L\,t\)
		is a valid choice for the statement of the lemma. The shift-invariant
		form \(\|\omega-\omega(0,0)\|_{C^0}\le 2L\|r\|_{C^2}\) requires no
		bound on \(\omega(0,0)\): the value \(e^{\,i\,\omega(0,0)}\) is determined
		by \(r\) through \(r_y(0,0)=(\cos\omega(0,0),\sin\omega(0,0),0)\), i.e.\
		\(\omega(0,0)\) is recovered from \(r\) modulo \(2\pi\), not as an
		absolute real number; all displayed quantities are invariant under
		\(\omega\mapsto\omega+2\pi k\), whence the left-hand side is a function
		of \(r\) alone. The slice form uses
		the slice condition \(|\omega(0,0)|\le\pi\), which follows from 
		the definition of the slice; it is not an additional assumption.
		
		\emph{Case \(m=1\).} From \(r_x=e_1\), the identity \(e_{1x}=-\omega_x\,e_2\) gives
		\(r_{xx}=-\omega_x\,e_2\). Since \(|e_2|=1\) (the frame is orthonormal by Lemma~\ref{lem:4a}(a)),
		\[
		|\omega_x|=|r_{xx}|\le\|r\|_{C^2}.
		\]
		Similarly, from \(r_y=\cos\omega\,e_1+\sin\omega\,e_2\) and \(e_{1y}=\sin\omega\,e_3\),
		\(e_{2y}=-\cos\omega\,e_3\), one obtains
		\(r_{yy}=\omega_y(-\sin\omega\,e_1+\cos\omega\,e_2)=\omega_y\,v\) with
		\(|v|=1\); hence
		\(|\omega_y|=|r_{yy}|\le\|r\|_{C^2}\). These identities are proved from the Gauss--Weingarten system alone; they
		do not use Case \(m=0\). Combined with the \(C^0\)-bound of Case \(m=0\)
		(which uses only these identities), we obtain
		\(\|\omega-\omega(0,0)\|_{C^1}\le(2L+2)\,\|r\|_{C^2}\), so
		\(\Psi_1(t)=(2L+2)\,t\) works.
		
		\emph{Inductive step.} Assume \(\Psi_j\) constructed for \(1\le j\le m-1\), so that
		\(\|\omega-\omega(0,0)\|_{C^j}\le\Psi_j(\|r\|_{C^{j+1}})\); in particular
		\(|\partial_x^j\omega|_{C^0}\le\Psi_j(\|r\|_{C^{j+1}})\) for
		\(1\le j\le m-1\). Put
		\(P_m:=\partial_x^{m+1}r+(\partial_x^m\omega)\,e_2\). Differentiating
		\(r_x=e_1\) \(m\) times and using \(e_{1x}=-\omega_x\,e_2\),
		\((e_2)_x=\omega_x\,e_1+e_3\), \((e_3)_x=-e_2\), one verifies by induction on \(m\)
		that \(P_m\) is a polynomial expression with constant, though in general
		\emph{signed}, coefficients in the frame entries \(e_i\) and in the pure
		\(x\)-derivatives \(\omega_x,\dots,\partial_x^{m-1}\omega\). For example,
		\[
		r_{xxx}=e_{1xx}=-\omega_{xx}\,e_2-\omega_x\,(e_2)_x
		=-\omega_{xx}\,e_2-\omega_x^2\,e_1-\omega_x\,e_3,
		\qquad\text{so}\qquad
		P_2=-\omega_x^2\,e_1-\omega_x\,e_3 .
		\]
		Since the frame is orthonormal, \(|e_i|\le1\); hence, taking absolute
		values of the signed monomials,
		\[
		|P_m|\le Q_m\bigl(|\partial_x\omega|_{C^0},\dots,|\partial_x^{m-1}\omega|_{C^0}\bigr)
		\]
		for a polynomial \(Q_m\) with \emph{nonnegative} coefficients (the sum of
		the absolute values of the coefficients of \(P_m\) as a polynomial in
		\(\omega_x,\dots,\partial_x^{m-1}\omega\) and in the frame entries).
		Applying the induction
		hypothesis,
		\[
		|P_m|\le Q_m\bigl(\Psi_1(\|r\|_{C^2}),\dots,\Psi_{m-1}(\|r\|_{C^m})\bigr).
		\]
		Therefore
		\[
		|\partial_x^m\omega|=|\partial_x^{m+1}r-P_m|\le\|r\|_{C^{m+1}}
		+Q_m\bigl(\Psi_1(\|r\|_{C^2}),\dots,\Psi_{m-1}(\|r\|_{C^m})\bigr).
		\]
		The same computation with \(y\) in place of \(x\) uses
		\(r_{yy}=\omega_y\,v\), \(|v|=1\), and \((v)_y=-\omega_y\,r_y-e_3\), giving the
		analogous bound for \(|\partial_y^m\omega|\).
		For the mixed derivatives, let \(a,b\ge1\) with \(a+b\le m\).
		Differentiating \(\omega_{xy}=\sin\omega\) gives
		\[
		\partial_x^a\partial_y^b\omega
		=\partial_x^{a-1}\partial_y^{b-1}(\sin\omega).
		\]
		The right-hand side is a polynomial in \(\sin\omega,\cos\omega\) and in
		derivatives of \(\omega\) of total order at most \(m-2\). By the induction
		hypothesis (including the case \(m=0\)), it is bounded by a continuous
		function of \(\|r\|_{C^{m-1}}\), hence of \(\|r\|_{C^{m+1}}\).
		Combining the pure and mixed bounds yields \(\Psi_m\).
	\end{proof}	
	
	\begin{theorem}[quotient model and homotopy type]\label{thm:structure}
		Let \(\QQ:=\SSp/2\pi\mathbb Z\) be the quotient of \(\SSp\) by the free action of
		Proposition~\ref{prop:kernel} (\(\omega\mapsto\omega+2\pi k\), \(k\in\mathbb Z\)
		constant), with the quotient topology, and let
		\(\tilde r:\QQ\to\RRW\), \(\tilde r([\omega])=r(\omega)\), be the induced map
		(this is the quotient of the full normalized reconstruction problem; it is
		\emph{not} the space of B\"acklund orbits, see Remark~\ref{rem:not-orbits}).
		
		\emph{(i)} \(\tilde r\) is a well-defined continuous bijection.
		
		\emph{(ii)} \(\QQ\) is a \(K(\mathbb Z,1)\)-space:
		\[
		\pi_1(\QQ)\cong\mathbb Z,\qquad \pi_j(\QQ)=0\ (j\ge2),
		\qquad \QQ\simeq S^1 .
		\]
		
		\emph{(iii)} The contraction of the Goursat data,
		\((\alpha,\beta)\mapsto(1-t)\,(\alpha,\beta)\), used to build the paths of
		Theorem~\ref{thm:main}, does \emph{not} descend to a well-defined assignment on
		\(\QQ\) (nor to a homotopy of \(\RRW\)): for \(\omega\in\SSp\) with Goursat data
		\((\alpha,\beta)\) and for \(\omega'=\omega+2\pi\), whose data are
		\((\alpha+2\pi,\beta+2\pi)\), we have \([\omega]=[\omega']\), yet for the
		contracted solutions \(\omega_t=\Psi((1-t)\alpha,(1-t)\beta)\) and
		\(\omega'_t=\Psi((1-t)(\alpha+2\pi),(1-t)(\beta+2\pi))\) one has
		\([\omega_{1/2}]\ne[\omega'_{1/2}]\), since
		\(\omega'_{1/2}(0,0)-\omega_{1/2}(0,0)=\pi\notin2\pi\mathbb Z\) (see
		Proposition~\ref{prop:kernel}). A descent would in
		particular make \(\QQ\) contractible and \(\pi_1(\QQ)\cong\mathbb Z\) trivial,
		contradicting (ii).
		
		\emph{(iv)} Consequently \(\RRW\) is path-connected but not contractible:
		by (v)--(vi) below, \(\RRW\cong S^1\times\mathcal D_0\), so its homotopy
		type is precisely that of the circle (the conclusion of
		Theorem~\ref{thm:main} is therefore far from the best possible topological
		statement); and the Goursat contraction used in Theorem~\ref{thm:main} does
		not descend to \(\RRW\), by (iii). The branch index
		\[
		\chi:\QQ\to S^1,\qquad \chi([\omega])=e^{\,i\,\omega(0,0)}
		\]
		is well defined and induces an isomorphism on \(\pi_1\); it is the obstruction to
		contractibility.
		
		\emph{(v) Homeomorphism.} The continuous bijection
		\(\tilde r:\QQ\to\RRW\) is a homeomorphism onto its image in the subspace
		topology of \(C^\infty(W,\RR^3)\) (proof below via compactness; a
		constructive alternative proof via the linear ODE recovery of
		Section~\ref{sec:constructive} is given in
		Proposition~\ref{prop:constructive}(iv)).
		
		\emph{(vi) Explicit model.} Let
		\(\mathcal D_0:=\{(\alpha,\beta)\in C^\infty([-L,L])^2:\ \alpha(0)=\beta(0)=0\}\).
		The map
		\[
		\QQ\longrightarrow S^1\times\mathcal D_0,\qquad
		[\omega]\longmapsto\bigl(e^{\,i\,\omega(0,0)},\,
		\omega(\cdot,0)-\omega(0,0),\,\omega(0,\cdot)-\omega(0,0)\bigr)
		\]
		is a homeomorphism; consequently
		\[
		\RRW\ \cong\ S^1\times\mathcal D_0,
		\qquad
		\RRW\simeq S^1,\qquad
		\pi_1(\RRW)\cong\mathbb Z,\qquad
		\pi_j(\RRW)=0\ (j\ge2).
		\]
		
		\emph{(vii) Strong deformation retraction.} Put \(c:=\omega(0,0)\),
		\(a(x):=\omega(x,0)-c\), \(b(y):=\omega(0,y)-c\). For \(t\in[0,1]\) define
		\[
		\mathcal H_t(r(\omega)):=r\bigl(\Psi(c+(1-t)a,\,c+(1-t)b)\bigr).
		\]
		The formula is well defined on \(\RRW\) (replacing \(\omega\) by \(\omega+2\pi k\)
		changes \(c\) by \(2\pi k\) and leaves \((a,b)\) unchanged, hence leaves
		\(\mathcal H_t(r(\omega))\) unchanged), continuous in \((r(\omega),t)\), and
		satisfies \(\mathcal H_0=\mathrm{id}\), \(\mathcal H_1(r(\omega))=r(\Psi(c,c))\).
		Let
		\[
		\Gamma(S^1):=\{r(\Psi(c,c)):\ c\in\mathbb R/2\pi\mathbb Z\}
		\subset\RRW.
		\]
		Then \(\Gamma(S^1)\cong S^1\), and \(\mathcal H_t\) fixes \(\Gamma(S^1)\)
		pointwise; hence \(\RRW\) strongly deformation retracts onto \(\Gamma(S^1)\).
	\end{theorem}
	
	\begin{proof}
		(i) Well-definedness is Proposition~\ref{prop:kernel}; continuity follows from the
		continuity of \(r:\SSp\to C^\infty(W,\RR^3)\) (Lemma~\ref{lem:imm}); bijectivity onto
		\(\RRW=\{r(\omega)\}\) is definitional, with injectivity given by
		Proposition~\ref{prop:kernel}.
		
		(ii) By Corollary~\ref{cor:slice} the action of \(2\pi\mathbb Z\cong\mathbb Z\) on
		\(\SSp\) is free and properly discontinuous; hence \(q:\SSp\to\QQ\) is a covering
		projection with deck group \(\mathbb Z\): the translates \(\omega+2\pi k\) are
		separated in the \(C^0\)-norm,
		\(\|\,(\omega+2\pi k)-\omega\,\|_{C^0}=2\pi|k|\ge2\pi\) for \(k\ne0\), so the
		translated neighborhoods \(U+2\pi k\), where \(U\) is a fixed \(C^0\)-ball of
		radius \(\pi\) around \(\omega\), are pairwise disjoint, while their images
		under the quotient map coincide: \(q^{-1}(q(U))=\bigsqcup_{k\in\mathbb Z}(U+2\pi k)\),
		and \(q\) restricts to a homeomorphism on each translate; this trivializes
		the covering.
		
		We now identify \(\QQ\) explicitly. By Lemma~\ref{lem:goursat} and the trace maps,
		\(\Psi\) is a homeomorphism \(\DD\cong\SSp\) (its inverse is
		\(\omega\mapsto(\omega(\cdot,0),\omega(0,\cdot))\)). Here
		\(\DD=\{(\alpha,\beta)\in C^\infty([-L,L])^2:\ \alpha(0)=\beta(0)\}\) is a closed
		linear subspace of the separable Fr\'echet space \(C^\infty([-L,L])^2\), and under
		this identification the action becomes
		\((\alpha,\beta)\mapsto(\alpha+2\pi k,\beta+2\pi k)\). Define the continuous linear
		functional
		\[
		\ell(\alpha,\beta):=\frac{\alpha(0)+\beta(0)}{4\pi},
		\qquad \ell\bigl((2\pi,2\pi)\bigr)=1,
		\]
		and the linear homeomorphism
		\[
		\DD\longrightarrow\ker\ell\times\mathbb R,\qquad
		d\longmapsto\bigl(d-\ell(d)\,(2\pi,2\pi),\ \ell(d)\bigr),
		\]
		inverse to \((v,t)\mapsto v+t\,(2\pi,2\pi)\). Under this split, the \(\mathbb Z\)-action
		is translation \(t\mapsto t+k\) on the second factor, while \(\ker\ell\) is fixed.
		The quotient map for the product \(\ker\ell\times\mathbb R\to\ker\ell\times S^1\)
		factors through \(q\), giving a continuous bijection
		\(\QQ\to\ker\ell\times S^1\); its inverse sends \((v,[t])\) to the class of
		\(v+t\,(2\pi,2\pi)\), and is continuous. Hence a homeomorphism
		\[
		\QQ\ \cong\ \ker\ell\times(\mathbb R/\mathbb Z)\ =\ \ker\ell\times S^1 .
		\]
		The closed linear subspace \(\ker\ell\) of a Fr\'echet space is itself Fr\'echet and
		contractible (linear homotopy \((v,s)\mapsto(1-s)v\)); hence
		\(\pi_1(\QQ)\cong\mathbb Z\), \(\pi_j(\QQ)=0\) for \(j\ge2\), and \(\QQ\simeq S^1\).
		Also \(\SSp\cong\DD\) is contractible (straight-line homotopy in \(\DD\)), agreeing
		with the universal cover picture.
		
		The map \(\chi\) is well defined (\(e^{\,i\,\omega(0,0)}\) is unchanged under
		\(\omega\mapsto\omega+2\pi k\)) and continuous: \(\mathcal S\) is not a vector space
		(a sum of two solutions of \(f_{xy}=\sin f\) need not be one), but
		ev\(_{(0,0)}:\omega\mapsto\omega(0,0)\) is the restriction to \(\SSp\subset
		C^\infty(W)\) of a continuous linear functional on \(C^\infty(W)\), so it is
		continuous, and \(\chi\) factors through the quotient \(q\). Under the product
		identification above, \(\omega=\Psi(d)\) satisfies
		\(\omega(0,0)=\alpha(0)=2\pi\,\ell(d)\), so
		\(\chi([\omega])=e^{\,2\pi i\,\ell(d)}\): \(\chi\) is exactly the projection
		\(\ker\ell\times S^1\to S^1\). Hence \(\chi\) is a homotopy equivalence
		\(\QQ\simeq S^1\). Concretely, a loop \(\gamma\) in
		\(\QQ\) at \([0]\) lifts to a path \(\hat\gamma\) in \(\SSp\) from \(0\) to some element of
		\(2\pi\mathbb Z\), i.e.\ to \(2\pi k\) with \(k\in\mathbb Z\) equal to the deck element
		of \(\gamma\); along \(\hat\gamma\) the value \(\omega(0,0)\) moves from \(0\) to \(2\pi k\),
		whence \(\chi\circ\gamma\) winds exactly \(k\) times around \(S^1\). Thus
		\(\chi_*:\pi_1(\QQ)\to\pi_1(S^1)\cong\mathbb Z\) sends the generator of
		\(\pi_1(\QQ)\cong\mathbb Z\) (once around, via the deck path) to the generator of
		\(\pi_1(S^1)\), so \(\chi_*\) is an isomorphism.

		(iii) The contraction used in Theorem~\ref{thm:main} is the contraction of the
		Goursat data, \((\alpha,\beta)\mapsto(1-t)(\alpha,\beta)\); note that for a genuine
		nonconstant solution \(\omega\) the scaled function \((1-t)\,\omega\) does not
		itself solve \(f_{xy}=\sin f\) in general, so the contraction must be performed on
		the data. Suppose the assignment \([\omega]\mapsto[\omega_t]\), where
		\(\omega_t=\Psi\bigl((1-t)\,\alpha,\,(1-t)\,\beta\bigr)\) with
		\((\alpha,\beta)\) the Goursat data of \(\omega\), descended to \(\QQ\).
		Choose \(\omega\in\SSp\) with data \((\alpha,\beta)\) and set
		\(\omega':=\omega+2\pi\), whose data are \((\alpha+2\pi,\beta+2\pi)\); then
		\([\omega]=[\omega']\) by Proposition~\ref{prop:kernel}. The contracted solution of
		the second representative is
		\(\omega'_t=\Psi\bigl((1-t)(\alpha+2\pi),(1-t)(\beta+2\pi)\bigr)\). Well-definedness
		at \(t=\frac12\) would force \([\omega_{1/2}]=[\omega'_{1/2}]\), i.e.\ by
		Proposition~\ref{prop:kernel},
		\(\omega'_{1/2}-\omega_{1/2}\equiv2\pi k\) for some \(k\in\mathbb Z\); evaluating at
		\((0,0)\), where \(\omega_{1/2}(0,0)=\frac{\alpha(0)}2\) and
		\(\omega'_{1/2}(0,0)=\frac{\alpha(0)}2+\pi\), gives
		\(\pi=2\pi k\), a contradiction. (The same failure occurs for every
		\(t\in(0,1)\): \(\bigl(\omega'_t-\omega_t\bigr)(0,0)=2\pi(1-t)\notin2\pi\mathbb Z\).)
		Hence the contraction of the Goursat data does not descend; neither \(\QQ\) nor
		\(\RRW\) carries it. This is also consistent with (ii): a descent would be a
		contraction of \(\QQ\) to the point \([0]\) (indeed \(K(p,1)=[0]\) for every
		\(p\)), contradicting \(\pi_1(\QQ)\cong\mathbb Z\) from (ii).

		(iv) Path-connectedness is Theorem~\ref{thm:main}. Non-contractibility:
		suppose \(\RRW\) were contractible; since \(\tilde r\) is a homeomorphism
		(parts (v)--(vi) below), a contraction of \(\RRW\) transports along
		\(\tilde r^{-1}\) to a contraction of \(\QQ\), which would be
		contractible, contradicting \(\pi_1(\QQ)\cong\mathbb Z\) from (ii). The
		branch index \(\chi\) was identified with the projection onto the
		\(S^1\)-factor in (ii); see also
		Proposition~\ref{prop:constructive}(iv) for the constructive route.
		
		(v) We must show that \(\tilde r^{-1}:\RRW\to\QQ\) is continuous. Both
		\(\QQ\) (homeomorphic, by part (ii), to \(\ker\ell\times S^1\), where
		\(\ker\ell\) is a closed linear subspace of the Fr\'echet space
		\(C^\infty([-L,L])^2\); note that \(\SSp\cong\DD\) is homeomorphic to a
		Fr\'echet space, though not itself a Fr\'echet vector space, since a sum of
		two solutions of \(f_{xy}=\sin f\) need not be one) and \(\RRW\) (a subset of
		the Fr\'echet space \(C^\infty(W,\RR^3)\)) are metrizable; it suffices to show
		that \(\tilde r^{-1}\) is sequentially continuous. Let \(\omega_j,\omega\in\SSp\)
		with \(r(\omega_j)\to r(\omega)\) in \(C^\infty(W,\RR^3)\).
		
		\emph{Step 1: branch selection.} From \(r_y(0,0)=(\cos\omega(0,0),\sin\omega(0,0),0)\)
		we have \(e^{\,i\omega_j(0,0)}\to e^{\,i\omega(0,0)}\). Choose \(k_j\in\mathbb Z\)
		such that \(u_j:=\omega_j-2\pi k_j\) satisfies \(u_j(0,0)\to\omega(0,0)\)
		(such \(k_j\) exists and is unique for large \(j\)). Then \(u_j\in\SSp\) and
		\(r(u_j)=r(\omega_j)\), so \(r(u_j)\to r(\omega)\) in \(C^\infty\).
		
		\emph{Step 2: boundedness.} By Step 1, \(|u_j(0,0)|\) is bounded (it
		converges to \(|\omega(0,0)|\)). By Lemma~\ref{lem:derivative-recovery},
		\(\|u_j-u_j(0,0)\|_{C^m}\le\Psi_m(\|r(u_j)\|_{C^{m+1}})\) for \(m\ge1\),
		and \(\|u_j-u_j(0,0)\|_{C^0}\le\Psi_0(\|r(u_j)\|_{C^2})\). Since
		\(\|r(u_j)\|_{C^{m+1}}\) is bounded (converging sequence), each
		\(\|u_j-u_j(0,0)\|_{C^m}\) is bounded; adding the bounded scalar
		\(|u_j(0,0)|\), we conclude that \((u_j)\) is bounded in every \(C^m(W)\).
		
		\emph{Step 3: compactness.} \(\SSp\) is a closed subset of \(C^\infty(W)\) (the map
		\(f\mapsto f_{xy}-\sin f\) is continuous). The uniform \(C^{m+1}\)-bounds of Step 2
		control equicontinuity in \(C^m\) on the compact square \(\overline W\); applying the
		Arzel\`a--Ascoli theorem successively in \(C^m(W)\), \(m=0,1,2,\dots\), and extracting
		diagonally, we obtain a subsequence
		\(u_{j_\ell}\) converging in \(C^\infty(W)\) to some \(u_*\in\SSp\). By continuity of \(r\), \(r(u_{j_\ell})\to r(u_*)\), so
		\(r(u_*)=r(\omega)\). By Proposition~\ref{prop:kernel},
		\(u_*=\omega+2\pi k\) for some \(k\in\mathbb Z\). Since
		\(u_*(0,0)=\lim u_{j_\ell}(0,0)=\omega(0,0)\), we have \(k=0\), hence
		\(u_*=\omega\).
		
		\emph{Step 4: uniqueness of the limit.} Every subsequence of \((u_j)\) has a
		further subsequence converging to \(\omega\); the limit is unique. Hence the
		whole sequence \(u_j\to\omega\) in \(C^\infty(W)\).
		
		Thus \(\tilde r^{-1}\) is sequentially continuous; since the topologies are
		metrizable, \(\tilde r\) is a homeomorphism onto \(\RRW\).
		
		(vi) The map
		\(j:\QQ\to S^1\times\mathcal D_0\), \([\omega]\mapsto(e^{\,i\omega(0,0)},\,
		\omega(\cdot,0)-\omega(0,0),\,\omega(0,\cdot)-\omega(0,0))\), is well defined
		(\(2\pi k\)-shifts do not change it) and continuous (evaluation at \(0\) and
		trace maps are continuous). It is injective: if two classes give the same
		\(c\) mod \(2\pi\) and the same \((a,b)\), choose real lifts of their
		representatives of \(c\) differing by \(2\pi k\); their Goursat data
		then differ by the same constant \(2\pi k\), so by Lemma~\ref{lem:goursat}
		the solutions differ by that constant. It is surjective: given
		\((c,a,b)\in(\mathbb R/2\pi\mathbb Z)\times\mathcal D_0\), choose any
		real lift \(\widehat c\) of \(c\); the solution
		\(\Psi(\widehat c+a,\widehat c+b)\) maps to \((c,a,b)\). Its inverse
		\((c,a,b)\mapsto[\Psi(\widehat c+a,\widehat c+b)]\) is well defined:
		changing a real lift of \(c\in S^1\) by \(2\pi k\) changes the
		Goursat solution by the same constant, hence does not change its class
		in \(\QQ\). It is continuous locally on \(S^1\times\mathcal D_0\):
		choose a continuous real lift of \(c\) on any open arc of \(S^1\),
		compose that lift with the continuous map \(\Psi\), and then pass to
		the quotient; on overlaps the local formulas agree by the same
		\(2\pi k\)-equivariance. Hence \(\QQ\cong S^1\times\mathcal D_0\). Combined
		with (v): \(\RRW\cong\QQ\cong S^1\times\mathcal D_0\). Since \(\mathcal D_0\) is
		a closed subspace of the Fr\'echet space \(C^\infty([-L,L])^2\), it is
		contractible (linear homotopy). Hence \(\RRW\simeq S^1\), \(\pi_1\cong\mathbb Z\),
		\(\pi_j=0\) for \(j\ge2\).
		
		(vii) Well-definedness: replacing \(\omega\) by \(\omega+2\pi k\) changes
		\(c\) by \(2\pi k\) and leaves \((a,b)\) unchanged, so \(c+(1-t)a\) and
		\(c+(1-t)b\) change by \(2\pi k\); applying \(\Psi\) changes the solution by
		\(2\pi k\) (Lemma~\ref{lem:goursat}); applying \(r\) leaves the immersion
		unchanged (Proposition~\ref{prop:kernel}). Continuity in \((r(\omega),t)\):
		work locally on a contractible neighborhood of \(r(\omega)\) in \(\RRW\).
		By parts~(v) and~(vi), \(r\mapsto(e^{ic},a,b)\) is continuous, where
		\(c=\omega(0,0)\), \(a=\omega(\cdot,0)-c\), \(b=\omega(0,\cdot)-c\); on the
		chosen contractible neighborhood the map \(r\mapsto e^{ic}\in S^1\) admits
		a continuous lift \(r\mapsto c\in\mathbb R\). With this local lift,
		\((r,t)\mapsto(c+(1-t)a,c+(1-t)b)\) is jointly continuous, and composing
		with \(\Psi\) (Lemma~\ref{lem:goursat}) and \(r\) (Lemma~\ref{lem:imm})
		gives continuity. Endpoints:
		\(\mathcal H_0(r(\omega))=r(\Psi(c+a,c+b))=r(\omega)\);
		\(\mathcal H_1(r(\omega))=r(\Psi(c,c))\). The circle
		\(\Gamma(S^1)\cong S^1\): by Proposition~\ref{prop:kernel},
		\(r(\Psi(c,c))=r(\Psi(c',c'))\) iff \(\Psi(c,c)-\Psi(c',c')\equiv 2\pi k\);
		evaluating at \((0,0)\) gives \(c-c'=2\pi k\). Fixed points: for
		\(r(\Psi(c,c))\in\Gamma(S^1)\), the data are \((c,c)\), so
		\(\mathcal H_t(r(\Psi(c,c)))=r(\Psi(c,c))\).
	\end{proof}
	
	\begin{remark}[the rigidity behind the homeomorphism]\label{rem:homotopy-type}
		Parts (v)--(vii) of Theorem~\ref{thm:structure} rest on the pointwise
		identity
		\[
		|\omega_x|=|r_{xx}|,\qquad |\omega_y|=|r_{yy}|
		\]
		valid even on the degeneracy loci \(\{\sin\omega=0\}\), together with its
		higher-order analogue (Lemma~\ref{lem:derivative-recovery}). The
		derivation above shows that no \emph{a priori} branch-flip analysis is
		needed: the reconstruction itself controls the sine--Gordon angle up to
		the \(2\pi\mathbb Z\)-shift, and the shift is fixed by the origin
		normalization. The constructive route of
		Section~\ref{sec:constructive} (Proposition~\ref{prop:constructive})
		makes this quantitative and explicit: it recovers the signed normalized
		Goursat data, and hence the class \([\omega]\in\QQ\), directly from \(r\),
		by solving a linear ODE system along the coordinate axes.
	\end{remark}
	
	\begin{remark}[the circle generating \(\pi_1(\RRW)\)]
		\label{rem:generator}
		By Theorem~\ref{thm:structure}(vii), \(\RRW\) strongly deformation retracts
		onto the circle
		\(\Gamma(S^1)=\{r(\Psi(c,c)):c\in\mathbb R/2\pi\mathbb Z\}\), whose points
		are the reconstructions of \emph{constant Goursat data}. Note that
		\(\Psi(c,c)\) is a constant sine--Gordon solution exactly when
		\(c\in\pi\mathbb Z\). In fact the whole family is explicit and depends on
		one real variable. For \(\lambda\ne0\), the map
		\((x,y)\mapsto\Psi(c,c)(\lambda x,y/\lambda)\) again solves
		\(\omega_{xy}=\sin\omega\) (because
		\(\partial_{xy}[\omega(\lambda x,y/\lambda)]=\omega_{xy}(\lambda x,y/\lambda)\))
		with the same axial data \((c,c)\), so by Lemma~\ref{lem:goursat}
		\(\Psi(c,c)(\lambda x,y/\lambda)=\Psi(c,c)(x,y)\) wherever both sides are
		defined; the cases \(\lambda>0\) and \(\lambda<0\) together with the
		transpose symmetry \(\Psi(c,c)(y,x)=\Psi(c,c)(x,y)\) (which follows from
		uniqueness of the Goursat solution with symmetric axial data), identify all
		points with the same value of \(u=xy\). Hence there is a function \(Y_c\)
		with
		\[
		\Psi(c,c)(x,y)=Y_c(xy);
		\]
		it is well defined on \([-L^2,L^2]\) and smooth: for the fixed positive
		window size \(L\), one may simply write
		\(Y_c(u)=\Psi(c,c)(L,u/L)\) for every \(u\in[-L^2,L^2]\), which is a
		smooth composition.
		Substituting into \(\omega_{xy}=\sin\omega\) gives
		\(Y_c'(xy)+xyY_c''(xy)=(uY_c')'|_{u=xy}=\sin Y_c(xy)\), so \(Y_c\) satisfies
		the regular-singular equation \((uY_c')'=\sin Y_c\) with \(Y_c(0)=c\)
		(note \(a_1=\sin c\) is forced, the indicial roots being \(0,0\)).
		Conversely, if \(Z\in C^2([-L^2,L^2])\) satisfies \((uZ')'=\sin Z\),
		\(Z(0)=c\), then \(Z(xy)\) is a \(C^2\) solution of \(f_{xy}=\sin f\) with
		the same axial data \((c,c)\), hence \(Z=Y_c\): uniqueness of the Goursat
		problem at the \(C^2\) level follows from the integral formulation
		\[
		f(x,y)=\alpha(x)+\beta(y)-\alpha(0)
		+\int_0^x\int_0^y\sin f(s,t)\,dt\,ds ,
		\]
		so that, for two solutions \(f_1,f_2\) with the same axial data, putting
		\(g:=|f_1-f_2|\) and
		\(I_x:=[\min(0,x),\max(0,x)]\), \(I_y:=[\min(0,y),\max(0,y)]\),
		\[
		g(x,y)
		\le\int_{I_x}\int_{I_y}L_{\sin}\,g(s,t)\,dt\,ds :
		\]
		for \((x,y)\) in each of the four \emph{closed quadrants} the oriented
		double integral in the identity above becomes, up to sign, an integral
		over the quadrant rectangle with \emph{nonnegative} lengths \(|x|\),
		\(|y|\), anchored at the axes (in a quadrant with \(x<0\) reflect
		\(\sigma=-s\), likewise for \(y\)). The Volterra iteration
		\(M\le L_{\sin}\!\int\!\!\int M\) on each such rectangle, with zero
		boundary data on the axes (the common value
		\(f_1(0,0)=f_2(0,0)=\alpha(0)\) is subtracted on the right so that the
		estimate starts from zero on the axes; the lower integration limit is
		the normalization point
		\((0,0)\)), and Gronwall's inequality
		then give \(f_1=f_2\) in each quadrant, hence on all of \(W\): this is
		what the anchored formulation above records, replacing the naive
		in-quadrant reading of the oriented integrals (Lemma~\ref{lem:goursat}
		supplies the \(C^\infty\)-level statement; the \(C^2\)-uniqueness used
		here needs only the same integral identity).
		No regular-singular ODE theory is needed: existence of \(Y_c\) is supplied
		by Lemma~\ref{lem:goursat} and uniqueness among such \(Z\) by the same
		lemma, so the characterization by \((uY_c')'=\sin Y_c\), \(Y_c(0)=c\) is
		not circular. Thus the retract circle is a circle of Amsler-type solutions
		\cite{Amsler1955,RogersSchief2002,Darboux1896}
		\(Y_c(xy)\), constant precisely when \(c\in\pi\mathbb Z\) (then the constant
		solution \(c\) has the same axial data, and uniqueness applies). For general
		\(c\notin\pi\mathbb Z\), \(\Psi(c,c)\) is a genuine two-variable solution
		with constant axial data \(c\); in particular it does not depend on
		\(x+y\) alone. The generator of
		\(\pi_1(\RRW)\cong\mathbb Z\) is the loop
		\(t\mapsto r(\Psi(c+2\pi t,c+2\pi t))\), \(t\in[0,1]\), i.e.\ the loop of
		reconstructions whose common boundary value \(c=\alpha_t(0)=\beta_t(0)\) winds
		once around \(\mathbb R/2\pi\mathbb Z\). The map
		\(\chi\circ\tilde r^{-1}:\RRW\to S^1\) sends this loop to the standard
		generator of \(\pi_1(S^1)\).
		Two geometric properties of this circle are recorded below: the
		characterization by straight characteristic axes
		(Proposition~\ref{prop:amsler-axes}) and the finite-distance
		degeneracy of every nonconstant member
		(Proposition~\ref{prop:amsler-degeneracy}).
	\end{remark}
	
	\begin{proposition}[intrinsic characterization of the Amsler core]
		\label{prop:amsler-axes}
		Let \(r=r(\omega)\in\RRW\). Here ``intrinsic'' refers to the
		normalized parametrized reconstruction together with its chosen
		characteristic axes, not to the underlying unparametrized surface or its
		Riemannian metric alone. The following are equivalent:
		\emph{(i)} \(r\in\Gamma(S^1)\), the circle of reconstructions of constant
		Goursat data of Theorem~\ref{thm:structure}(vii) and
		Remark~\ref{rem:generator} (the Amsler circle);
		\emph{(ii)} \(r_{xx}(x,0)=0\) for all \(x\in[-L,L]\), and
		\(r_{yy}(0,y)=0\) for all \(y\in[-L,L]\).
		Moreover, in this case, writing \(c:=\omega(0,0)\),
		\[
		r(x,0)=(x,0,0),\qquad r(0,y)=(y\cos c,\ y\sin c,\ 0):
		\]
		both characteristic coordinate axes are straight lines through the
		normalization point, meeting there at the oriented angle \(c\).
	\end{proposition}
	
	\begin{proof}
		\emph{(i)\(\Rightarrow\)(ii) and the axis formulas.} If
		\(r\in\Gamma(S^1)\), then \(\omega=\Psi(c,c)\), so by the constant axial
		data \(\omega_x(x,0)=0\) and \(\omega_y(0,y)=0\). From \eqref{eq:gw},
		\(r_{xx}=\bm e_{1x}=-\omega_x\bm e_2\), so \(r_{xx}(x,0)=0\); and
		\(r_y=\cos\omega\,\bm e_1+\sin\omega\,\bm e_2\), so differentiating,
		\(r_{yy}=\omega_y(-\sin\omega\,\bm e_1+\cos\omega\,\bm e_2)\) and hence
		\(r_{yy}(0,y)=0\). Along the \(x\)-axis, \(\bm e_{1x}=-\omega_x\bm e_2=0\)
		with \(\bm e_1(0,0)=(1,0,0)\), so \(\bm e_1\equiv(1,0,0)\) and
		\(r(x,0)=(x,0,0)\). Along the \(y\)-axis, \(r_{yy}(0,y)=0\) with
		\(r_y(0,0)=(\cos c,\sin c,0)\), so
		\(r(0,y)=(y\cos c,\,y\sin c,\,0)\).
		\emph{(ii)\(\Rightarrow\)(i).} By \eqref{eq:gw},
		\(r_{xx}=-\omega_x\bm e_2\) with \(\|\bm e_2\|\equiv1\)
		(Lemma~\ref{lem:4a}(a)); thus \(r_{xx}(x,0)=0\) forces
		\(\omega_x(x,0)=0\) on \([-L,L]\), so the axial trace \(\omega(\cdot,0)\)
		is constant, equal to \(c\); likewise \(\omega(0,\cdot)\equiv c\).
		Uniqueness of the Goursat problem (Lemma~\ref{lem:goursat}) gives
		\(\omega=\Psi(c,c)\), hence \(r\in\Gamma(S^1)\).
	\end{proof}

	\begin{proposition}[characteristic-axis bending energy]\label{prop:amsler-energy}
		For \(r=r(\omega)\in\RRW\), define
		\[
		\mathcal E(r):=\int_{-L}^L|r_{xx}(x,0)|^2\,dx+
		\int_{-L}^L|r_{yy}(0,y)|^2\,dy.
		\]
		Writing \(a_\omega(x)=\omega(x,0)-\omega(0,0)\) and
		\(b_\omega(y)=\omega(0,y)-\omega(0,0)\), one has
		\[
		\mathcal E(r)=\int_{-L}^L|a_\omega'(x)|^2\,dx+
		\int_{-L}^L|b_\omega'(y)|^2\,dy.
		\]
		Under the canonical deformation \(\mathcal H_t\) of
		Theorem~\ref{thm:structure}(vii),
		\[
		\mathcal E(\mathcal H_t(r))=(1-t)^2\mathcal E(r),
		\qquad 0\le t\le1.
		\]
		Moreover, \(\mathcal E(r)=0\) if and only if
		\(r\in\Gamma(S^1)\). Thus the Amsler core is exactly the zero set
		(and global minimizer set) of this nonnegative characteristic-axis
		bending energy.
	\end{proposition}
	
	\begin{proof}
		From \eqref{eq:gw}, \(r_{xx}=-\omega_x\bm e_2\) and
		\(r_{yy}=\omega_y(-\sin\omega\,\bm e_1+\cos\omega\,\bm e_2)\);
		the frame is orthonormal by Lemma~\ref{lem:4a}(a), so their norms are
		\(|\omega_x|\) and \(|\omega_y|\). On the axes these equal
		\(|a_\omega'|\) and \(|b_\omega'|\), respectively, proving the
		displayed identity. The deformation scales the normalized Goursat data
		\(a_\omega,b_\omega\) by \(1-t\), so the energy scales by
		\((1-t)^2\). Finally, \(\mathcal E(r)=0\) iff both derivatives
		\(a_\omega'\) and \(b_\omega'\) vanish; since \(a_\omega(0)=
		b_\omega(0)=0\), this means \(a_\omega=b_\omega=0\), and
		Proposition~\ref{prop:amsler-axes} gives \(r\in\Gamma(S^1)\).
		The converse follows from the same proposition.
	\end{proof}
	
	\begin{proposition}[finite-distance degeneracy of the Amsler family]
		\label{prop:amsler-degeneracy}
		Let \(c\notin\pi\mathbb Z\) and let \(Y_c\) be the profile of
		Remark~\ref{rem:generator}; applying Lemma~\ref{lem:goursat} on
		arbitrarily large windows (the restrictions coincide by uniqueness),
		\(Y_c\) is a well-defined smooth function on
		\([0,\infty)\) solving \((uY_c')'=\sin Y_c\), \(Y_c(0)=c\). Then there
		exists \(u_*=u_*(c)\in(0,\infty)\) with \(Y_c(u_*)\in\pi\mathbb Z\) (for
		\(c\in(0,\pi)\): \(Y_c(u_*)=\pi\)). Consequently:
		\emph{(i)} the reconstruction \(r(\Psi(c,c))\) is regular at the origin
		and in a neighborhood of it (\(\sin c\ne0\)), but on the enlarged window
		\(W_\Lambda=[-\Lambda,\Lambda]^2\) with \(\Lambda\ge\sqrt{u_*}\) its
		degeneracy locus contains the intersection
		\(\{(x,y)\in W_\Lambda:\ x>0,\ y>0,\ xy=u_*\}\), which is a
		nontrivial hyperbola arc for \(\Lambda>\sqrt{u_*}\) and may reduce to
		the single corner at \(\Lambda=\sqrt{u_*}\); regularity throughout
		a fixed window \(W\) is therefore \emph{not} guaranteed for the Amsler
		circle. \emph{(ii)} The only members of \(\Gamma(S^1)\) whose
		degeneracy locus is the entire window are \(r(0)\) and \(r(\pi)\)
		(Remark~\ref{rem:obstruction-origin}): \(\sin\Psi(c,c)\equiv0\) forces
		\(Y_c\), a continuous function with values in \(\pi\mathbb Z\), to be
		constant, i.e.\ \(c\in\pi\mathbb Z\).
	\end{proposition}
	
	\begin{proof}
		We prove the claim for \(0<c<\pi\) and then reduce the general case to
		it. First, if \(c=c_0+2\pi k\) with \(c_0\in(0,\pi)\) and
		\(k\in\mathbb Z\), then \(Y_c=Y_{c_0}+2\pi k\) by uniqueness among
		regular solutions (the shifted function \(Y_{c_0}+2\pi k\) again solves
		\((uZ')'=\sin Z\) with \(Z(0)=c\), since
		\(\sin(Y_{c_0}+2\pi k)=\sin Y_{c_0}\), and regular solutions with the
		same initial value coincide), so
		\(\sin Y_c(u_*)=\sin Y_{c_0}(u_*)=0\) for the
		\(u_*\) found below for \(c_0\); thus it suffices to treat
		\(c\in(0,2\pi)\setminus\{\pi\}\). Second, if \(c\in(\pi,2\pi)\), put
		\(c_0:=2\pi-c\in(0,\pi)\): the function \(2\pi-Y_{c_0}\) is again a
		regular solution of \((uZ')'=\sin Z\) with \(Z(0)=c\), so
		\(Y_c=2\pi-Y_{c_0}\) by uniqueness. Consequently, throughout the
		common domain,
		\[
		\sin Y_c(u)=-\sin Y_{c_0}(u).
		\]
		Thus the two profiles have the same zero set, and in particular the zero
		\(u_*\) obtained for \(c_0\) is also a zero of \(\sin Y_c\). So let
		\(0<c<\pi\).
		Substitute \(z=2\sqrt u\) on \(u\ge0\) and put \(v(z):=\pi-Y_c(z^2/4)\).
		Direct differentiation (\(v'=-\frac z2Y_c'(z^2/4)\to0\), so
		\(v\in C^1\), and
		\(v''+z^{-1}v'=-Y_c'(z^2/4)-uY_c''(z^2/4)=-(uY_c')'=-\sin
		Y_c=-\sin v\)) gives
		\[
		(zv')'=-z\sin v,\qquad v(0)=\pi-c\in(0,\pi),\qquad v'(0)=0 .
		\]
		Suppose, for contradiction, that \(v>0\) on \([0,\infty)\). We first
		justify that \(v\) cannot leave the interval \((0,\pi)\) through its
		upper endpoint. As long as \(0<v<\pi\), the integral identity
		\(v'(z)=-z^{-1}\int_0^z s\sin v(s)\,ds\) gives \(v'(z)<0\).
		Thus, up to any hypothetical first exit from \((0,\pi)\), one has
		\(v(z)\le v(0)=\pi-c<\pi\), so continuity rules out exit through
		\(\pi\); the supposition \(v>0\) rules out exit through \(0\).
		Consequently \(0<v(z)\le\pi-c<\pi\) for all \(z\ge0\), and the
		integral identity is valid globally.
		Choose \(z_0>0\) and set \(A:=\int_0^{z_0}s\sin v(s)\,ds>0\) (the
		integrand is continuous and positive, since \(v(s)\in[v(z_0),
		\pi-c]\subset(0,\pi)\) for \(s\in[0,z_0]\)). For \(z\ge z_0\),
		\[
		zv'(z)=-\int_0^z s\sin v(s)\,ds\le-A,
		\qquad\text{so}\qquad
		v(z)\le v(z_0)-A\log\frac{z}{z_0},
		\]
		which becomes negative for large \(z\), contradicting \(v>0\). Hence
		\(v\) has a first positive zero \(z_*>0\). Since \(0<v(s)<\pi\)
		for \(0\le s<z_*\), the integral identity gives the strict inequality
		\[
		z_*v'(z_*)=-\int_0^{z_*}s\sin v(s)\,ds<0.
		\]
		Thus \(v'(z_*)<0\). As \(v'(z)=-\frac z2Y_c'(z^2/4)\), we obtain
		\[
		Y_c'(u_*)=-\frac{2}{z_*}v'(z_*)>0,\qquad u_*:=z_*^2/4>0.
		\]
		In particular, \(Y_c\) crosses the level \(\pi\) strictly from below
		to above at \(u_*\), and \(\sin\Psi(c,c)|_{\{xy=u_*\}}=\sin Y_c(u_*)=0\)
		on the quadrant
		\(xy>0\); the arc in (i) is nonempty as soon as
		\((\sqrt{u_*},\sqrt{u_*})\in W_\Lambda\). This proves (i) for
		\(0<c<\pi\), and the reduction above transfers it to all
		\(c\notin\pi\mathbb Z\). Finally, (ii): if
		\(\sin\Psi(c,c)\equiv0\) on \(W\), then \(\sin Y_c\equiv0\) on
		\([-L^2,L^2]\), so \(Y_c\), being continuous with values in the
		discrete set \(\pi\mathbb Z\), is constant; by uniqueness the solution
		with data \((c,c)\) is then the constant solution, which requires
		\(c\in\pi\mathbb Z\), and conversely for \(c\in\pi\mathbb Z\) the
		members are \(r(0)\) and \(r(\pi)\)
		(Remark~\ref{rem:obstruction-origin}).
	\end{proof}

	\begin{theorem}[uniform degeneracy of the Amsler core]\label{thm:amsler-uniform}
		There is a universal threshold
		\[
		L_0:=j_{0,1}\sqrt{\frac\pi8}\approx1.507 ,
		\]
		(\(j_{0,1}\approx2.4048256\) the first positive zero of \(J_0\)) with
		the following property. For every \(L\ge L_0\) and every
		\(c\notin\pi\mathbb Z\), the Amsler member \(r(\Psi(c,c))\) meets the
		degeneracy locus on \(W=[-L,L]^2\); equivalently,
		\[
		\Gamma(S^1)\cap\RRW^{\mathrm{imm}}=\varnothing ,
		\]
		the circle of constant-Goursat-data reconstructions contains no genuine
		immersion on such windows. For \(c\in\pi\mathbb Z\) the member is the
		constant solution and is degenerate everywhere.
	\end{theorem}
	
	\begin{proof}
		By the reductions of Proposition~\ref{prop:amsler-degeneracy} it
		suffices to treat \(0<c<\pi\). Put \(u=xy\) and consider the two radial
		reductions of the seed: on \(u\ge0\), \(v_+(z):=\pi-Y_c(z^2/4)\), and on
		\(u\le0\), \(v_-(z):=Y_c(-z^2/4)\), both regarded as even functions of
		\(z\ge0\). Each satisfies (by the differentiation computation of
		Proposition~\ref{prop:amsler-degeneracy}, for \(v_+\) on \(u\ge0\), and
		by the identical computation with \(t=-z^2/4\) for \(v_-\), using
		\(-(tY_c')'=-\sin Y_c\)) the Bessel-type ODE
		\[
		v''+\frac1z\,v'=-\sin v,\qquad z>0,
		\]
		with \(v_+(0)=\pi-c\), \(v_-(0)=c\), and \(v_\pm'(0)=0\). At least one
		of \(v_\pm(0)\) lies in \((0,\pi/2]\); call the corresponding solution
		\(v\). On any interval before its first zero where \(0<v\le\pi/2\), the identity
		\[
		v'(z)=-\frac1z\int_0^z s\sin v(s)\,ds<0
		\]
		shows that \(v\) is strictly decreasing; hence it remains in
		\((0,\pi/2]\) up to its first zero \(z_0\) (if any).
		
		On \((0,z_0)\) concavity of \(\sin\) on \([0,\pi/2]\) gives
		\(\sin v\ge\frac2\pi v=:a\,v\). Compare \(v\) with the solution \(p\) of
		\[
		p''+\frac1zp'=-a\,p,\qquad p(0)=1,\quad p'(0)=0,
		\qquad p(z)=J_0\bigl(z\sqrt{a}\bigr),
		\]
		whose first positive zero is at
		\(Z:=j_{0,1}/\sqrt a=j_{0,1}\sqrt{\pi/2}\), and \(p>0\) on \([0,Z)\).
		For the Wronskian \(W:=z\,(v'p-v\,p')\) a direct computation using both
		equations gives
		\[
		W'=z\,p\,\bigl(a\,v-\sin v\bigr)\le0
		\qquad\text{on }(0,\min\{z_0,Z\}),
		\]
		where \(p>0\) on \((0,Z)\) and \(\sin v\ge av\); moreover the
		inequality is strict for \(0<v<\pi/2\), which holds for \(z>0\)
		before the first zero because \(v\) is strictly decreasing. With
		\(W(0)=0\) this yields \(W<0\) there. Thus
		\[
		\Bigl(\frac vp\Bigr)'=\frac{W}{z\,p^2}\le0
		\]
		and \(v/p\le v(0)/p(0)=v(0)<\infty\) there. If \(v\) had no zero
		on \((0,Z]\), then \(v(Z)>0\) while \(p(z)\to0^+\) as
		\(z\uparrow Z\), forcing \(v/p\to+\infty\), a contradiction. If the
		first zero were exactly \(Z\), then \(W(Z)=Z(v'p-vp')(Z)=0\), contrary
		to the strict decrease \(W<0\) on \((0,Z)\). Therefore the first zero
		satisfies \(z_0<Z\), and
		\[
		|u_*|:=\frac{z_0^{\,2}}4<\frac{Z^2}4
		=\frac{j_{0,1}^{\,2}\pi}{8}.
		\]
		At the first zero, the product coordinate is branch-dependent:
		\[
		u_*=
		\begin{cases}
			+z_0^2/4,&v=v_+,\\
			-z_0^2/4,&v=v_-.
		\end{cases}
		\]
		At \(u=u_*\), the seed value satisfies \(Y_c(u_*)\in\pi\mathbb Z\)
		(\(v=0\) means \(Y_c=\pi\) for \(v_+\), and \(Y_c=0\) for \(v_-\)),
		so \(\sin\omega=\sin Y_c(u)\) vanishes at a point of \(W\) with
		\(xy=u_*\). Since \(|u_*|<Z^2/4\), the hyperbola has a nontrivial intersection
		with \(W\) for every \(L\ge Z/2=j_{0,1}\sqrt{\pi/8}=L_0\). Thus \(r(\Psi(c,c))\) meets the degeneracy locus, proving the
		theorem for \(0<c<\pi\); the cases \(c\in(\pi,2\pi)\) and
		\(c\notin(0,2\pi)\) reduce to it exactly as in
		Proposition~\ref{prop:amsler-degeneracy}.
	\end{proof}
	\begin{remark}[the geometric meaning of the topological obstruction]
		\label{rem:obstruction-origin}
		The nontrivial fundamental group \(\pi_1(\RRW)\cong\mathbb Z\) of
		Theorem~\ref{thm:structure} describes winding in the \emph{space of
			normalized reconstructions}; it does not by itself assert winding around a
		physical singularity, a hole of a pseudospherical surface, or a complete
		immersion of \(H^2\). Nevertheless, it does force degeneracy at the
		normalization point along every nontrivial loop. Indeed, by
		Theorem~\ref{thm:structure}(vi) the quotient coordinate is
		\([\,\omega(0,0)\,]\in S^1\); a loop with nonzero winding in \(\RRW\) has an
		angle coordinate whose lift passes through values \(0\) and \(\pi\)
		modulo \(2\pi\), so it must meet the set
		\[
		\mathcal R_W^{\mathrm{deg},0}:=\{r(\omega)\in\RRW:\ \sin\omega(0,0)=0\}
		\]
		of reconstructions that are degenerate \emph{at the origin}
		\((0,0)\in W\) (the degeneracy locus \(\Sigma(r(\omega))\) then contains
		\((0,0)\)); away from the origin the same loop may consist entirely of
		genuine-immersion points, and conversely points of
		\(\RRW\setminus\mathcal R_W^{\mathrm{deg},0}\) may still have degeneracy loci
		disjoint from the origin but otherwise arbitrary. The two marked points of
		the generating circle (Remark~\ref{rem:generator}), that is, the two
		\emph{constant-data} reconstructions
		\[
		r(0)(x,y)=(x+y,0,0)
		\qquad\text{and}\qquad
		r(\pi)(x,y)=(x-y,0,0),
		\]
		have rank one at \emph{every} point of \(W\) (their differentials are
		\((dx+dy,\,0,\,0)\) and \((dx-dy,\,0,\,0)\) respectively, of rank one
		everywhere), matching the full degeneracy of the sine (both correspond
		to constant solutions with \(\sin\omega\equiv0\)); and they are
		\emph{distinct} elements of \(\RRW\), since \((x+y,0,0)\neq(x-y,0,0)\) as maps on \(W\) (and,
		equivalently, by Proposition~\ref{prop:kernel}: \(\pi\notin2\pi\mathbb Z\)).
		They are the only reconstructions in the full atlas with rank one
		everywhere: if \(\sin\omega\equiv0\), continuity on the connected window
		forces \(\omega\equiv m\pi\), and modulo the \(2\pi\)-fiber relation
		(Proposition~\ref{prop:kernel}) the reconstruction is \(r(0)\) or \(r(\pi)\).
		The full subspace structure of the origin-degeneracy set
		\(\{r:\sin\omega(0,0)=0\}=B_0\sqcup B_\pi\) and of its complement is
		recorded in Corollary~\ref{cor:origin-walls}.
	\end{remark}
	
	\begin{corollary}[the origin-degeneracy walls]
		\label{cor:origin-walls}
		Under the product model \(\RRW\cong S^1\times\DD_0\) of
		Theorem~\ref{thm:structure}(vi), define the two
		\emph{origin-degeneracy walls}
		\[
		B_0:=\{r(\omega)\in\RRW:\ \omega(0,0)\in2\pi\mathbb Z\},
		\qquad
		B_\pi:=\{r(\omega)\in\RRW:\ \omega(0,0)\in\pi+2\pi\mathbb Z\};
		\]
		then \(\{r(\omega):\ \sin\omega(0,0)=0\}=B_0\sqcup B_\pi\), and the
		walls meet the Amsler circle exactly at its two constant members:
		\(B_0\cap\Gamma(S^1)=\{r(0)\}\), \(B_\pi\cap\Gamma(S^1)=\{r(\pi)\}\).
		Moreover:
		\emph{(i)} \(B_0\cong B_\pi\cong\DD_0\); in particular both walls are
		contractible, being the slices \(\{c=0\}\) and \(\{c=\pi\}\) of the
		product model.
		\emph{(ii)}
		\(\RRW^{\mathrm{reg},0}:=\RRW\setminus(B_0\cup B_\pi)\), the open
		subspace of reconstructions that are immersions \emph{at the origin},
		is
		\[
		(S^1\setminus\{0,\pi\})\times\DD_0
		\ \cong\
		\bigl((0,\pi)\times\DD_0\bigr)\sqcup
		\bigl((\pi,2\pi)\times\DD_0\bigr):
		\]
		it has exactly two path-connected components, both contractible,
		distinguished by the sign of \(\sin\omega(0,0)\), and they intersect
		\(\RRW^{\mathrm{imm}}\) in the sign sectors
		\(A_+\), \(A_-\) of Proposition~\ref{prop:disconnected}.
		\emph{(iii)} The component classification of \(\RRW^{\mathrm{reg},0}\)
		is thus complete, whereas for its open subspace
		\(\RRW^{\mathrm{imm}}\) of everywhere-genuine immersions the exact
		count of path components remains open
		(Remark~\ref{rem:sections-open}, (O1)).
	\end{corollary}
	
	\begin{proof}
		\(\sin\omega(0,0)=0\) iff the class of \(\omega(0,0)\) in
		\(\mathbb R/2\pi\mathbb Z\) is \(0\) or \(\pi\), which gives the
		decomposition \(B_0\sqcup B_\pi\); on \(\Gamma(S^1)\) the coordinate is
		\(c\), so the intersections with the walls are the two marked points.
		(i) By Theorem~\ref{thm:structure}(vi), \((a,b)\mapsto
		r(\Psi(c+a,c+b))\) is a homeomorphism of \(\DD_0\) onto the slice
		\(\{c\}\times\DD_0\), which is exactly \(B_0\) (respectively
		\(B_\pi\)); \(\DD_0\) is contractible by the linear homotopy.
		(ii) The same homeomorphism identifies \(\RRW^{\mathrm{reg},0}\) with
		\((S^1\setminus\{0,\pi\})\times\DD_0\); the circle minus two points is
		the disjoint union of the two open intervals \((0,\pi)\) and
		\((\pi,2\pi)\), each product is contractible (interval and \(\DD_0\)
		are), and the two clopen products are therefore exactly the two
		path-connected components, the sign of \(\sin\omega(0,0)\) being
		positive on the first and negative on the second. (iii) follows from
		\(\RRW^{\mathrm{imm}}\subset\RRW^{\mathrm{reg},0}\) and
		Proposition~\ref{prop:disconnected}.
	\end{proof}
	
	\begin{remark}[why contractibility is not claimed]
		\(\SSp\) is contractible and \(r:\SSp\to\RRW\) is a continuous surjection; but the contraction of the Goursat data, \((\alpha,\beta)\mapsto(1-t)(\alpha,\beta)\), is
		not constant on the fibers of
		\(r\) (Theorem~\ref{thm:structure}(iii)). Nor can the quotient be avoided by passing
		to framed immersions: since \(M_z(\omega+2\pi k)=M_z(\omega)\) for constant \(k\),
		the Gauss--Weingarten propagator satisfies
		\(F(\omega+2\pi k)=F(\omega)\), so the map
		\(\omega\mapsto(F(\omega),r(\omega))\) has exactly the same fibers
		\(2\pi\mathbb Z\), and the set of framed immersions is its image, not
		\(\SSp\) itself. What \emph{is} contractible is the parameter space: the space of
		solutions \(\SSp\) (equivalently, solutions with a chosen \(2\pi\)-branch, i.e.\
		the Goursat data \(\DD\)), not the space of immersions, framed or not.
		The quotient \(\QQ\simeq S^1\) records precisely the choice of the
		\(2\pi\)-branch, that is, the value of \(\omega(0,0)\) modulo
		\(2\pi\); this is a branch statement in solution space, not a
		geometric winding around a singular locus of a surface.
	\end{remark}
	
	% ============================================================
	\section{Outlook: open questions}\label{sec:outlook}
	
	We record the open questions left by this paper and the current status of
	the previously raised items (one of which, (O3), is settled below in
	the form of Proposition~\ref{prop:stability}), several of which parallel
	the natural follow-up directions for the research programme of \cite{TK2026}.
	
	\emph{(O1) Individual path-connectedness of the sign sectors.} Are the two sign
	sectors \(A_+\) and \(A_-\) of Proposition~\ref{prop:disconnected}
	individually path-connected (Remarks~\ref{rem:sections-open}
	and~\ref{rem:path-cuspidal})? An affirmative answer yields
	\(\#\pi_0(\RRW^{\mathrm{imm}})=2\); a negative one would reveal additional
	geometric obstructions beyond the value and the sign of the origin angle.
	For the coarser origin-regular subspace
	\(\RRW^{\mathrm{reg},0}=\RRW\setminus(B_0\cup B_\pi)\) the answer is
	known: exactly two path-connected components, both contractible
	(Corollary~\ref{cor:origin-walls}); (O1) concerns the genuinely
	everywhere-regular locus.
	
	\emph{(O1a) Failure of positivity preservation and finite-time exit of the
		canonical contraction.} A direct nonlinear comparison counterexample
	comes from the two exact sine--Gordon solutions
	\[
	u_1\equiv\pi,\qquad u_2(x,y):=Y_c(xy),\qquad 0<c<\pi.
	\]
	Their characteristic traces satisfy \(u_1-u_2=\pi-c>0\) on both
	axes, but Proposition~\ref{prop:amsler-degeneracy} gives a finite
	\(u_*>0\) with \(Y_c(u_*)=\pi\), and the strict-crossing identity
	\(Y_c'(u_*)>0\) implies \(Y_c(u)<\pi\) just before and
	\(Y_c(u)>\pi\) just after \(u_*\). Thus \(u_1-u_2<0\) at interior points with \(xy>u_*\) sufficiently
	close to \(u_*\), in a sufficiently large window. Positive
	characteristic boundary difference is therefore not preserved by the
	nonlinear Goursat problem; the proposed linearization around
	\(u\equiv\pi\) is unnecessary.
	
	Moreover, the canonical data contraction can leave \(A_+\) at a
	finite time. Fix \(L\ge L_0\) and take the regular one-soliton
	\[
	q(x,y)=4\arctan e^{-x-y-3L},\qquad
	c=q(0,0)=4\arctan e^{-3L}\in(0,\pi/2).
	\]
	This is the BT of the vacuum with parameter \(a=1\), and
	\(0<q<\pi\) on \(W\), so \(r(q)\in A_+\). Contract its normalized
	Goursat data linearly toward the constant data \((c,c)\); the path
	starts at \(q\) and ends at the Amsler member \(\Psi(c,c)\).
	Theorem~\ref{thm:amsler-uniform} on the negative-product
	branch gives a first zero at \(u_*=-z_0^2/4\) with \(z_0<Z=2L_0\).
	Here \(v_-(s)=Y_c(-s^2/4)\) has \(0<v_-(s)\le c<\pi/2\) for
	\(0\le s<z_0\), and its radial equation is
	\((zv_-^{\prime})^{\prime}=-z\sin v_-\). Integrating from \(0\) to \(z_0\) gives
	\[
	z_0v_-^{\prime}(z_0)=-\int_0^{z_0}s\sin v_-(s)\,ds<0.
	\]
	Thus \(v_-^{\prime}(z_0)<0\), so the profile crosses zero strictly into
	the negative values. Choose \(z>z_0\) close enough that
	\(Y_c(-z^2/4)\in(-\pi,0)\), and put \(P=(-z/2,z/2)\in W\)
	(possible since \(z<2L\)). Then \(\sin q(P)>0\) initially, whereas
	\(\sin\Psi(c,c)(P)<0\) at the endpoint. By continuity of the
	contraction path at this fixed \(P\), there is \(t_*\in(0,1)\) with
	\(\sin\omega_{t_*}(P)=0\). Hence the canonical contraction exits
	\(A_+\) at a finite time for this explicit datum. This does not resolve
	individual path-connectedness of \(A_+\) or \(A_-\), nor does it
	prove that every natural contraction path exits.
	
	\emph{(O2) Classification of Bäcklund orbits.} By the reversibility
	identity of Remark~\ref{rem:not-orbits}, finite-chain B\"acklund
	reachability is an equivalence relation already on \(\SSp\), so
	\((O2)\) is the classification of the resulting orbits, not the
	verification of the partition property; the classification itself
	remains open.
	
	\emph{(O3) Quantitative inverse stability.} The quantitative inverse and
	direct estimates are now available at matched regularity. For \(k\ge2\),
	Proposition~\ref{prop:stability}(i) gives
	\[
	\rho_k([\omega],[\omega'])\le C_i(k,L,R_r)
	\|r(\omega)-r(\omega')\|_{C^{k+1}}
	\]
	on sets bounded by \(R_r\) in the reconstruction \(C^{k+1}\)-norm.
	Corollary~\ref{cor:lossless} gives the converse matched-scale estimate
	\[
	\|r(\omega)-r(\omega')\|_{C^{k+1}}
	\le C_f^*(k,L,B)\,\rho_k([\omega],[\omega'])
	\]
	for aligned representatives with \(\|\omega\|_{C^k},\|\omega'\|_{C^k}
	\le B\). On a reconstruction-bounded subset, Lemma~\ref{lem:derivative-recovery}
	provides the source bound \(B=\Psi_k(R_r)+2\pi\) after aligning the
	angle lifts, so the forward constant is evaluated at this source bound
	(and not at the reconstruction bound \(R_r\)). Consequently the two
	estimates yield a genuine bi-Lipschitz equivalence between \(\rho_k\)
	and the \(C^{k+1}\)-reconstruction metric on subsets with the stated
	boundedness. The removal of boundedness restrictions and
	the sharpness of constants remain open.
	
	\emph{(O4) Geometry and genericity of degeneracy strata.} The
	degeneracy locus \(\Sigma(r)=\{\sin\omega=0\}\), its regular part, and
	the stratification by order of vanishing of \(\sin\omega\) are intrinsic
	to \(r\) and invariant under the \(2\pi\)-shift. Thus these stratified
	data descend to \(\QQ\) and to \(\RRW\). The open questions concern the
	geometry of the strata themselves: which stratification types occur,
	their cuspidal-edge versus higher-degeneracy character
	(Remark~\ref{rem:cuspidal}), and their genericity along the loops of
	Remarks~\ref{rem:generator} and~\ref{rem:obstruction-origin}.
	
	\section*{Declarations}
	\textbf{Funding.} Authors declare that no funds, grants, or other support were received during the preparation of this manuscript.
	
	\textbf{Competing interests.} Authors have no relevant financial or non-financial interests to disclose.
	
	\section*{ORCID}
	
	Anton Y. Kalmykov (\href{https://orcid.org/0009-0001-7185-4367}{ORCID: 0009-0001-7185-4367})
	\\
	Alexander Timmermans (\href{https://orcid.org/0009-0007-1942-3934}{ORCID: 0009-0007-1942-3934})

\end{document}